\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[numbers,sort&compress]{natbib}\usepackage[hidelinks,pdfauthor={Dale James Raymond},pdftitle={An exact positive de Bruijn--Newman constant for an Epstein zeta function}]{hyperref}
\newcommand{\doi}[1]{doi: \href{https://doi.org/#1}{\begingroup\urlstyle{rm}\nolinkurl{#1}\endgroup}}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\suppfile}[1]{\texttt{\detokenize{#1}}}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\tstar}{t_*}
\newcommand{\tzero}{t_0}
\newcommand{\Qf}{Q_{15}}
\newcommand{\Lam}{\Lambda_{Q_{15}}}

\title{An exact positive de Bruijn--Newman constant\\for an Epstein zeta function}
\author{Dale James Raymond\thanks{Copyright \textcopyright\ 2026 Dale James Raymond.
This manuscript is licensed under Creative Commons Attribution 4.0 International:
\url{https://creativecommons.org/licenses/by/4.0/}.}\\[3pt]
\small\href{https://orcid.org/0009-0001-1682-8529}{ORCID: 0009-0001-1682-8529}}
\date{2 December 2026}

\begin{document}
\maketitle
\begin{abstract}
For the principal Epstein zeta function of discriminant $-15$, the
de Bruijn--Newman constant is identified with a unique nondegenerate
double-zero time and enclosed between explicit rationals differing by
$10^{-30}$. In the wide normalisation specified below,
its value is $0.305270713024307340259337414216\ldots$.
The proof combines a Gaussian-smoothed heated functional equation,
uniform bounds for the actual lattice coefficients, validated finite
contours and a relative strip-contraction theorem with a marked quartet.
At time $219/800$, every unmarked zero lies in $|\operatorname{Im}z|<1/4$;
all such zeros are real by $61/200$, strictly before the marked quartet
lands. The infinite-height argument is analytic. The finite certificates
use exact arithmetic, directed intervals and an explicitly bounded
binary64 transform. Complete analytic proofs, error bounds and a
reproducibility specification are included.
\end{abstract}



\section{Introduction}\label{sec:intro}

The de Bruijn--Newman deformation replaces a real even Fourier kernel
$\Phi(u)$ by $e^{tu^2}\Phi(u)$. For kernels with sufficient decay, this
produces a family of real entire functions satisfying the backward heat
equation. When the all-real times form a nonempty proper half-line, its
endpoint is the Newman constant. The theorem below establishes that
property directly for the present family. Generalised constants for
arithmetic families are studied in \cite{Stopple2014,Dobner2021}. De Bruijn's strip-contraction
theorem and Newman's work on
real-zero-preserving transforms provide the classical framework
\cite{deBruijn1950,Newman1976}; Newman and Wu give a modern account
\cite{NewmanWu2020}.

This paper determines that threshold for the principal Epstein zeta
function associated with $m^2+mn+4n^2$, in the classical Epstein family
\cite{Epstein1903}. Equivalently, this is the
principal partial zeta function of the imaginary quadratic field
$\mathbb Q(\sqrt{-15})$, whose class group has order two. Its completion
has one $\Gamma(s)$ factor, hence analytic degree two, and a symmetry
about $\operatorname{Re}s=1/2$.
The positive threshold is identified by a certified local collision;
the main problem is proving that no other nonreal zeros survive longer.

Three ingredients make that global conclusion possible. First, a
Gaussian contour split gives an absolutely convergent heated approximate
functional equation with explicit error. Second, the positive lattice
coefficients make its first term dominate uniformly at sufficiently
large height. Third, a marked-pair version of strip contraction allows
one isolated quartet to be retained while every other zero is brought
to the real axis. The remaining bounded region is covered by continuous
argument-principle certificates. Effective separation into finite
computation and analytic tails has precedents in the heat-flow analysis
of the Riemann $\xi$ function \cite{Polymath2019}; every coefficient and
gamma estimate used here is derived for $Q_{15}$. A scan of finitely many zeros is not
used as a global input.

Exact positive thresholds already occur for finite Fourier kernels, and
exact values are also known in the function-field setting
\cite{NewmanWu2020,ACM2014}. Even the phrase ``Dirichlet
series with a functional equation'' does not exclude elementary finite
examples: if $L=\log2$, then
\[
 F(s)=1+3\,2^{-s}+2\,4^{-s},\qquad
 2^{s-1/2}F(s)=2\cosh\bigl((s-1/2)L\bigr)+3/\sqrt2.
\]
Its wide-normalisation heat flow and threshold are
\[
2e^{tL^2/4}\cos(Lz/2)+3/\sqrt2,\qquad
\frac{4\log(3/(2\sqrt2))}{L^2}>0.
\]
The contribution here is the rigorous identification for the specified
classical Epstein zeta function, with its infinite arithmetic coefficient
sequence and infinitely many zeros. No broader priority claim is needed
for the theorem.

\paragraph{Organisation.}
Sections~\ref{sec:definition}--\ref{sec:completion} give the complete
logical argument and explain the two mechanisms that determine the last
collision. The appendices supply the structural identities, uniform
analytic estimates and numerical error bounds. Section~\ref{sec:repro}
describes the accompanying certificates, their trust assumptions and
verification scope.

\section{The exact function, normalisation and result}\label{sec:definition}

Let \(\chi_D(n)=(D/n)\) denote the primitive quadratic character of
fundamental discriminant \(D\). Initially for \(\re s>1\), put
\begin{align}
 \Qf(s)&=\frac{\zeta(s)L(s,\chi_{-15})+
                         L(s,\chi_{-3})L(s,\chi_5)}2 \notag\\
 &=\frac12\sum_{(m,n)\in\mathbb Z^2\setminus\{(0,0)\}}
                         (m^2+mn+4n^2)^{-s}.
 \label{eq:Q}
\end{align}
The arithmetic interpretation follows from
$\mathcal O_{\mathbb Q(\sqrt{-15})}=\mathbb Z[(1+\sqrt{-15})/2]$:
$m^2+mn+4n^2$ is the element norm and the only units are $\pm1$, so
the factor $1/2$ counts principal integral ideals. The two reduced
positive forms of discriminant $-15$ are $[1,1,4]$ and $[2,1,2]$,
giving class number two; the displayed Dirichlet-product identity is
the corresponding genus-character decomposition.
Set \(c=2\pi/\sqrt{15}\),
\begin{equation}
 \gamma(s)=s(s-1)c^{-s}\Gamma(s),\qquad
 C(s)=\gamma(s)\Qf(s)=C(1-s).
 \label{eq:completion}
\end{equation}
Analytic continuation makes \(C\) entire. The heat normalisation in this
paper is
\begin{equation}
 C_t=e^{(t/4)\partial_s^2}C,\qquad
 H_t(z)=C_t\!\left(\frac{1+\ii z}{2}\right),\qquad
 \partial_tH_t=-\partial_z^2H_t.
 \label{eq:normalization}
\end{equation}
The integral definition below makes this meaningful for every real \(t\).
In particular, \(|\re z|=2|\im s|\) and
\(|\im z|=2|\re s-1/2|\). If time is instead defined as the coefficient
of \(\partial_s^2\), its threshold is \(\Lam/4\).
Define $\mathcal A=\{t\in\mathbb R:H_t\text{ has only real zeros}\}$
and $\Lam=\inf\mathcal A$. The following theorem proves directly
that $\mathcal A$ is a nonempty closed half-line with a finite endpoint.

\Needspace{25\baselineskip}
\begin{theorem}\label{thm:main}
Let $(x_*,\tstar)$ be the unique solution of
$H_t(x)=\partial_xH_t(x)=0$ in the rational box
\begin{align*}
x_-&=30.434670862075221588457977061089,\\
x_+&=30.434670862075221588457977061090,\\
t_-&=0.305270713024307340259337414216,\\
t_+&=0.305270713024307340259337414217,
\end{align*}
where $x_-<x<x_+$ and $t_-<t<t_+$.
Existence, uniqueness and nondegeneracy are proved in
Appendix~\ref{comp:collision}. Then every zero of \(H_t\) is real if and only if
\(t\ge\tstar\). Consequently \(\Lam=\tstar\), with the exact rational
enclosure
\begin{equation}
 \boxed{\begin{aligned}
 0.305270713024307340259337414216&<\Lam\,,\\
 \Lam&<0.305270713024307340259337414217.
 \end{aligned}}\label{eq:decimal}
\end{equation}
The collision coordinate is
\(x_*=30.4346708620752215884579770610896330\ldots\).
\end{theorem}

The decimals in \eqref{eq:decimal} are outward rational endpoints,
with thirty digits after the decimal point. The exact constant is the
implicitly characterised collision time, rather than a terminating
decimal. A finer enclosure from the supplementary high-precision certificates
is also recorded in the companion package. No extra printed digit is
needed in the global proof.

\section{The actual heat flow and its local collision}

Write
\(r(k)=\#\{(m,n)\in\mathbb Z^2:m^2+mn+4n^2=k\}\).
One exact kernel is
\begin{align}
 H_t(z)&=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\dd u,\label{eq:thetaheat}\\
 \Phi(u)&=\sum_{k\ge1}r(k)\,2ck e^{3u}
                         (ck e^{2u}-2)e^{-ck e^{2u}}.\label{eq:Phi}
\end{align}
The theta functional equation makes \(\Phi\) even. It is real on the
real axis, analytic for \(|\im u|<\pi/4\), and decays doubly
exponentially at both ends of every narrower horizontal strip.
The factor \(s(s-1)\) in the completion is already included in
\eqref{eq:Phi}. These identities and the following structural facts
are proved in Appendix~\ref{app:structure}.

\paragraph{Growth and the genuine semigroup.}
For example, on the real axis the proved majorant is
\[
 |\Phi(u)|\le2000\exp\{5|u|-e^{2|u|}\}.
\]
It implies local uniform convergence of \eqref{eq:thetaheat} and all
the derivatives used below. Thus \(H_t\) is real entire, even in \(z\),
nonzero as a function, and of order at most one. For \(\tau\ge0\),
\begin{equation}
 H_{t+\tau}(z)=\frac1{\sqrt\pi}\int_\R e^{-v^2}
                       H_t(z+2\ii\sqrt\tau\,v)\dd v.
 \label{eq:heatidentity}
\end{equation}
Substitution of \eqref{eq:thetaheat}, absolute Fubini, and the elementary
Gaussian integral prove \eqref{eq:heatidentity}. In particular, subsequent
polynomial approximation arguments apply to the actual family.

\paragraph{A certified fold.}
The local certificates evaluate the full kernel, its derivatives and
their analytic truncation errors using exact-integer balls or directed
intervals. The 384-bit and 512-bit integer-ball lanes were replayed;
an independent rational contraction bounds the finer box. They prove
existence and uniqueness of \((x_*,\tstar)\) and
\[
 H_{\tstar}''(x_*)>0.
\]
Because \(\partial_tH=-H''\), the leading local expansion is
\begin{equation}
 H_{\tstar+\tau}(x_*+w)
  =H_{\tstar}''(x_*)\left(\frac{w^2}{2}-\tau\right)
    +O\bigl(|w|^3+|\tau w|+\tau^2\bigr).
 \label{eq:fold}
\end{equation}
It yields a nonreal conjugate pair immediately before \(\tstar\).
Evenness yields its reflection near \(-x_*\). The marked object
therefore has four nonreal zeros globally. A count of two in the positive
half-plane is a count of one half of this quartet.

\paragraph{A global outer strip.}
The separate exact initial-strip certificate proves that every zero of
\(H_0\) has \(|\im z|<7/5\). Standard strip contraction, also obtainable
from the polynomial argument in Section~\ref{sec:motion}, gives, at
\begin{equation}
 \tzero=\frac{219}{800},\qquad
 |\im z|^2\le\frac{49}{25}-2\tzero=\frac{113}{80}.
 \label{eq:outerstrip}
\end{equation}
In particular the entire zero set at \(\tzero\) lies below both
\(61/50\) and \(5/4\) in absolute imaginary height. This is an
infinite-zero statement, supplied independently of the finite contours.
The Euler-product phase estimate and its explicit prime tail are proved
in Appendix~\ref{app:initialstrip}.

\paragraph{The proof obligation that determines the clock.}
The next three sections establish that every \emph{unmarked} zero at
\(\tzero\) satisfies \(|\im z|<1/4\). Together with the compact disk
isolation, this gives the exact collapse time
\begin{equation}
 S=\tzero+\frac{(1/4)^2}{2}=\frac{61}{200}=0.305<\tstar.
 \label{eq:clock}
\end{equation}

\section{An effective Gaussian-smoothed heated functional equation}

For \(\im s>0\), define
\begin{gather}
 \alpha(s)=\frac{\gamma'(s)}{\gamma(s)},\quad
 M_t(s)=\gamma(s)e^{t\alpha(s)^2/4},\quad
 F(w)=\tfrac12\erfc(-w/2),\notag\\
 S_t(s)=\sum_{n\ge1}a_n n^{-s-t\alpha(s)/2}
          e^{t(\log n)^2/4}F(\alpha(s)-\log n),\quad
 a_n=r(n)/2.\label{eq:smoothedsum}
\end{gather}
Here \(a_n\ge0\), \(a_1=1\); the reflected quantities use the same
meromorphic logarithmic derivative \(\alpha\) and respect conjugation.

\begin{lemma}[Effective heated approximation]\label{lem:afe}
Let \(t=219/800\), \(s=(1+y)/2+\ii T\), \(N=T/c\ge22000\), and
\(1/4\le y\le61/50\). Then the sums in \eqref{eq:smoothedsum}
converge absolutely and
\begin{equation}
 C_t(s)=M_t(s)S_t(s)+M_t(1-s)S_t(1-s)+E_t(s)+E_t(1-s),
 \label{eq:afe}
\end{equation}
where
\begin{equation}
 \frac{|E_t(s)|+|E_t(1-s)|}{|M_t(s)|}<\frac1{20},\qquad
 \left|\frac{M_t(1-s)}{M_t(s)}\right|
             \le\frac{1001}{1000}N^{-y}.\label{eq:afebounds}
\end{equation}
For \(-11/100\le\sigma\le111/100\),
\(\left|\alpha(\sigma+\ii T)-(\log N+\ii\pi/2)\right|\le5/T\).
\end{lemma}

\begin{proof}[Proof and explicit error accounting]
Start from the exact integral, for any \(d>0\),
\[
 I(s)=\frac1{2\pi\ii}\int_{\re w=d}C(s+w)e^{w^2}\frac{\dd w}{w}.
\]
Moving the line across zero and using \(C(s)=C(1-s)\) proves
\(C(s)=I(s)+I(1-s)\). The connecting integrals vanish because the
Gaussian dominates the order-one growth. Apply the real heat convolution
\[
 C_t(s)=\frac1{\sqrt{\pi t}}\int_\R e^{-v^2/t}C(s+v)\dd v.
\]
For each displacement \(v\), choose
\(d(v)=\max\{1/10,6/5-\re s-v\}\). Then
\(\re(s+v+w)\ge6/5\), where coefficient positivity and elementary
lattice counting give \(|\Qf(s+v+w)|\le\Qf(6/5)<9\).
On each branch of \(d(v)\) the Gaussian majorant has negative
quadratic coefficient \(1-1/t\) in \(v\); it also contains
\(e^{-(\im w)^2}\). All integral and series interchanges are therefore
absolute.

Replace \(\gamma(s+v+w)\) by
\(\gamma(s)e^{\alpha(s)(v+w)}\). The contour integral equals
\(F(\alpha(s)-\log n)\), and the real Gaussian integral equals
\(e^{t(\alpha(s)-\log n)^2/4}\), proving the main terms in
\eqref{eq:afe}. The smoothing supplies eventual decay
\(\exp\{-(1-t)(\log n)^2/4+O(\log n)\}\).

For \(|\im w|\le T/2\), the trigamma series gives
\( |(\log\gamma)''|\le8/T^2+\pi/T<4/T\) along every required segment,
including arbitrarily large positive real displacements. Taylor's
integral remainder and closed Gaussian moments bound the relative error.
For \(|\im w|>T/2\), the true gamma factor and its linear replacement
are bounded separately; their paired normalised contribution is
\(<10^{-999}\). The digamma estimate supplies the stated \(\alpha\)
bound, and integration across the reflected horizontal segment proves
the second inequality in \eqref{eq:afebounds}.

The full explicit small-contour envelope decreases with \(N\); its
directed upper value at \(N=22000\) is less than
\(0.048353636839839<0.049\). Adding the far contribution is still
less than \(1/20\). Appendix~\ref{app:afe} gives the complete majorants, the monotonicity
argument and the scalar inequalities used in this bound.
\end{proof}

\section{Uniform arithmetic dominance and the infinite tail}

\begin{lemma}[Arithmetic certificate]\label{lem:arithmetic}
For every \(N\ge30000\), \(1/4\le y\le61/50\), and both complex
parameters satisfying
\[
 |\re\alpha_\pm-\log N|\le\frac1{7000},\qquad
 \bigl||\im\alpha_\pm|-\pi/2\bigr|\le\frac1{7000},
\]
the two sums of the form \eqref{eq:smoothedsum}, with real parts
\(\sigma_\pm=(1\pm y)/2\) and arbitrary height phases, satisfy
\begin{equation}
 |S_+-1|+|\rho S_-|<\frac78
 \quad\text{whenever}\quad
 |\rho|\le\frac{1001}{1000}N^{-y}.\label{eq:arithmetic}
\end{equation}
\end{lemma}

\begin{proof}[Analytic bounds and finite arithmetic]
Let \(A(u)=\sum_{n\le u}a_n\). The unit lattice cell has
\(q(v)=v_1^2+v_1v_2+4v_2^2\le3/2\). Enlarging the ellipse by these
cells and comparing areas gives
\[
 A(u)\le\frac\pi{\sqrt{15}}
       (\sqrt u+\sqrt{3/2})^2-\frac12
       \le\frac56u\qquad(u\ge10000).
\]
Exact integer enumeration through \(K=1{,}500{,}000\) gives
\(A(K)=1{,}216{,}714\). Every later coefficient is included using
Abel summation: for a positive decreasing weight \(f\),
\begin{equation}
 \sum_{n>K}a_nf(n)
 \le\left(\frac56K-A(K)\right)f(K)
                    +\frac56\int_K^\infty f(u)\dd u.\label{eq:Abel}
\end{equation}
All weights reduce to Gaussians in \(\log u\); a concave tangent
bounds the integral explicitly, with its positive decay parameter
checked by intervals.

The complex error function is enclosed by a 160-term power series
with a proved absolute remainder below \(10^{-40}\). Its derivative
enlarges each value to cover the entire parameter cell. Two finite
\(N\)-ranges are checked with directed intervals. For \(N\ge40000\),
the coefficient majorant is maximised pointwise over the whole
unbounded interval \(\log N\ge\log40000\); this gives a Gaussian
envelope followed again by \eqref{eq:Abel}. Thus the last range is
covered analytically for every \(N\), with no height sampling.

The reflected factor is \(n^{y/2}N^{-y}\); its monotonicity in \(y\)
changes when \(n>N^2\). That extra tail is bounded separately by
\(<10^{-7}\). The first coefficient's smoothing error is
\(<10^{-11}\). Including these corrections and the reflected factor,
the certified lower margins for \(1-|S_+-1|-|\rho S_-|\) are:
\begin{center}
\begin{tabular}{lc}
\toprule
Entire range & Strict lower bound\\
\midrule
\(30000\le N\le33000\)&\(0.14825\)\\
\(33000\le N\le40000\)&\(0.17052\)\\
\(N\ge40000\)&\(0.13923\)\\
\bottomrule
\end{tabular}
\end{center}
Every bound exceeds \(1/8\), proving \eqref{eq:arithmetic}.
Appendix~\ref{app:arithmetic} gives the full coefficient envelopes and
tail estimates. Both lemmas use the same $\alpha$ and the same heat
normalisation; their parameter domains are compared explicitly below.
\end{proof}

\begin{proposition}[Actual-function tail]\label{prop:tail}
At \(\tzero=219/800\), put \(X_0=120000\pi/\sqrt{15}\).
Then \(H_{\tzero}(z)\ne0\) whenever
\[
 |\re z|\ge X_0=97338.68822336668\ldots,
 \qquad \frac14\le|\im z|\le\frac{61}{50}.
\]
\end{proposition}
\begin{proof}
For \(x=|\re z|\), \(y=|\im z|\), use
\(s_+=(1+y)/2+\ii x/2\). The functional equation and conjugation
identify \(|H_{\tzero}(z)|=|C_{\tzero}(s_+)|\). The actual \(\alpha\)
errors obey \(5/T<1/7000\). Lemmas~\ref{lem:afe} and
\ref{lem:arithmetic} give
\[
 \frac{|C_{\tzero}(s_+)|}{|M_{\tzero}(s_+)|}
       >\frac18-\frac1{20}=\frac3{40}.
\]
The denominator is nonzero at these heights, and \(x=2cN\).
\end{proof}

\section{The finite bridge and the global quarter strip}

\paragraph{Low rectangle.}
At the exact time \(\tzero\), a directed degree-20 Taylor contour
certificate proves winding number one on
\[
 [-1/10,40]+\ii[1/4,13/10].
\]
All 338 accepted boundary segments exclude zero. A Rouch\'e disk of
radius \(10^{-6}\) about the recorded exact rational centre, numerically
\[
 30.49104669980592358064+0.25329077278629736754\,\ii
\]
contains one zero and lies inside the previously isolated marked pair's
disk. Hence the sole upper-rectangle zero is the marked upper zero.
Appendix~\ref{comp:local} gives the derivative bounds, the continuous
contour test and the exact rational centre used by the certificate.

\paragraph{Scaled transform on the remaining finite rectangle.}
Set
\[
 \phi=\frac\pi4-\frac1{5000},\quad h=\frac1{65536},\quad
 J=393216,\quad K_\phi(u)=e^{\tzero(u+\ii\phi)^2}\Phi(u+\ii\phi).
\]
Contour shifting gives the zero-equivalent function
\begin{equation}
 g(z)=e^{\phi z}H_{\tzero}(z)
      =\frac12\int_\R K_\phi(u)e^{\ii zu}\dd u,
 \qquad
 G(z)=\frac h2\sum_{j=-J}^{J}K_\phi(jh)e^{\ii zjh}.
 \label{eq:finiteG}
\end{equation}
The analytic quadrature lemma proves \(|g-G|<0.001\) uniformly on
\(|\re z|\le100000\), \(|\im z|\le3/2\). Specifically, a full-line
norm bound \(<1.5\times10^{17}\) on shifts \(\phi\pm0.00015\)
gives alias error \(<0.000734138281\), while the omitted central-shift
nodes contribute \(<3.1\times10^{-26}\). These are analytic bounds on
complete contours, verified by exact and directed scalar checks.

The 393,217 nonnegative kernel nodes are enclosed with 128-bit directed
MPFR arithmetic. Modular theta transformations reduce their evaluation
to short series with bounded derivative tails. The explicit length
\(2^{24}\) radix-2 transform has a proved per-output rounding bound
\(25\cdot2^{-43}\) times the coefficient \(\ell^1\) bound.
Fourteen-node interpolation controls every intervening contour point.
The exact curvature constant is
\[
 \frac{768170636117}{2671391923200}<0.288,
\]
and the interpolation perturbation bound is less than three times the
sample error. A derivative remainder follows from the frequencies
\(|jh|\le6\) in the exact finite sum \(G\).

The run reserves analytic error 10, exceeding the proved bound, and
certifies the positively oriented rectangle
\begin{equation}
 \mathcal R=
 [1629\pi/128,4000000\pi/128]+\ii[1/4,5/4].\label{eq:R}
\end{equation}
All \(7{,}996{,}806\) boundary segments pass the continuous nonvanishing
test. After all errors and variations, the absolute clearances exceed
323 on the bottom, 2822 on the top, 246 on the left and 42472 on the
right. Exact dyadic-polygon ray crossings give total winding zero.
The continuous homotopy transfers this count to \(g\), hence to \(H\).
Thus \(\mathcal R\), including its boundary, contains no zero.
The complete kernel, quadrature, transform and interpolation proofs
appear in Appendices~\ref{comp:quadrature} and~\ref{comp:fft}.

\begin{proposition}[Global initial remainder strip]\label{prop:quarter}
Every unmarked zero of \(H_{219/800}\) satisfies \(|\im z|<1/4\).
\end{proposition}
\begin{proof}
The exact overlaps
\[
 \frac{1629\pi}{128}<40,
 \qquad \frac{4000000\pi}{128}>\frac{120000\pi}{\sqrt{15}}
\]
join the low rectangle, \(\mathcal R\), and Proposition~\ref{prop:tail}.
Equation~\eqref{eq:outerstrip} excludes all higher imaginary parts.
Reality and evenness cover the three reflected regions.
\end{proof}

\section{Marked-pair geometry and the collapse theorem}\label{sec:motion}

The fixed disks centred at \(\pm30.5\), of radius \(3/4\), contain
exactly two zeros each for every
\(t\in[1/4,T_+]\), where \(T_+=0.30527071302431>\tstar\).
Uniform contour bounds over arc and time boxes prove this all-times
assertion. The local fold and the forward real splitting at a real
multiple zero identify a single continued simple nonreal conjugate
pair in each disk until \(\tstar\). A nonreal multiple zero would
already require at least four zeros in that disk after conjugation.

Write the resulting marked quartet as
\(\pm a(t)\pm\ii b(t)\), with \(a(t),b(t)>0\) before the fold.
An inner-disk certificate proves that the disks centred at
\(\pm30.5\), radius \(1/2\), contain exactly these pairs for every
\(t\in[219/800,61/200]\). Its 160 accepted arc/time boxes use
Taylor degrees 20 in space and 8 in time, with analytically bounded
remainders. Therefore
\begin{equation}
 |a(t)-30.5|+b(t)<\frac{\sqrt2}{2}<\frac34.
 \label{eq:containment}
\end{equation}
Each moving disk \(|z\mp a(t)|<b(t)\) lies inside a fixed outer disk,
whose only zeros are the marked pair. Every unmarked zero is excluded
from both moving disks through \(S\). The uniform time-dependent contour certificates are proved in
Appendix~\ref{comp:disks}.

Pairing conjugate zero forces to control a separated population is used
in \cite[Proposition~3.3]{Polymath2019}. Planat develops a related
two-envelope comparison
\cite[Propositions~3.3 and~4.2]{Planat2026Collective}. The present
argument applies this sign condition through moving disks around the
marked quartet and supplies the canonical-product limit in
Appendix~\ref{app:motion}.

\begin{lemma}[Marked-quartet contraction]\label{lem:collapse}
For a nonzero real even entire flow of order less than two satisfying
\eqref{eq:heatidentity}, suppose a simple marked quartet continues
until a real landing at \(T\). If every other zero initially satisfies
\(|\im z|\le B\), and those zeros are excluded from the two moving
pair disks through \(S=t_0+B^2/2<T\), then every unmarked zero is real
for \(S\le t<T\), and every zero at \(T\) is real.
\end{lemma}

\begin{proof}[Mechanism and passage to the entire flow]
For a real polynomial satisfying \(p_t=-p_{zz}\), a simple zero obeys
\(z_j'=2\sum_{k\ne j}(z_j-z_k)^{-1}\). Let \(x+\ii y\), \(y>0\),
have maximal unmarked imaginary part. Its conjugate contributes
\(-1/y\) to \(y'\), and every other unmarked zero contributes a
nonpositive amount. The combined contribution of \(a\pm\ii b\) is
\begin{equation}
 -\frac{4y\bigl((x-a)^2+y^2-b^2\bigr)}
 {\bigl((x-a)^2+(y-b)^2\bigr)
  \bigl((x-a)^2+(y+b)^2\bigr)}\le0.\label{eq:pairforce}
\end{equation}
The sign is precisely the moving-disk exclusion. Hence
\((y^2)'\le-2\). Local Hermite splitting
\cite[Proposition~3.1(ii)]{Polymath2019} handles multiple zeros,
and upper right Dini derivatives handle switches of the highest branch.

For the entire function, truncate its even canonical product in complete
symmetry orbits, retaining the quartet, and evolve each full polynomial
by its own exact heat operator. Order \(<2\) gives a uniform bound
\(C\exp(C|z|^p)\), \(p<2\), so the Gaussian identity proves local
uniform convergence of these flows. The marked paths converge uniformly
on compact time intervals. Approximate moving-disk inequalities have
an error tending to zero; the resulting height comparison passes to
the limit by Rouch\'e's theorem. This proves
\[
 |\im z(t)|^2\le\max\{B^2-2(t-t_0),0\}
\]
for every unmarked zero, without assuming an attained maximum among
infinitely many zeros.

At \(S\), new full canonical-product truncations have exactly four
nonreal zeros. Polynomial heat flow cannot increase that number:
forward splitting at a real collision is real. Approximation transfers
the bound of four to the entire flow. The marked quartet exhausts it
until \(T\); at \(T\), any other nonreal zero would persist just before
\(T\), a contradiction. Appendix~\ref{app:motion} gives the full limiting argument, including
the approximate disk inequalities and the nonreal-zero count. No heat equation for a deflated quotient is assumed.
\end{proof}

\section{Completion of the theorem and its mathematical mechanism}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The structural hypotheses of Lemma~\ref{lem:collapse} follow from
\eqref{eq:thetaheat} and \eqref{eq:heatidentity}. The outer and inner
contour counts give the continued marked quartet and its moving-disk
exclusion. Proposition~\ref{prop:quarter} supplies the global initial
strip for every unmarked zero, including arbitrarily large real parts.
Apply the lemma with
\[
 t_0=\frac{219}{800},\qquad B=\frac14,\qquad
 S=\frac{61}{200},\qquad T=\tstar.
\]
Every unmarked zero is real by \(S\), which is strictly less than
\(\tstar\) by the certified rational enclosure. From \(S\) until
\(\tstar\), at most four nonreal zeros are possible, and the marked
quartet supplies all four. At \(\tstar\) it lands. Thus every zero
of \(H_{\tstar}\) is real.

Starting the canonical-product approximation at \(\tstar\) with
real-rooted polynomials proves preservation of real zeros for all later
times. Conversely, \eqref{eq:fold} supplies nonreal zeros arbitrarily
close to \(\tstar\) from below. If any earlier time had only real
zeros, forward preservation would contradict those nonreal zeros.
The set of all-real times is consequently exactly
\([\tstar,\infty)\), and \(\Lam=\tstar\).
\end{proof}

\subsection*{Why the high zeros cease to be the obstruction}

The logarithmic slope of the completed gamma factor is approximately
\(\log N+\ii\pi/2\). Positive heat consequently shifts the effective
Dirichlet exponent to the right by approximately
\((t/2)\log N\). At increasing height this suppresses the later
coefficients relative to the first coefficient \(a_1=1\). At positive
distance \(y\) from the symmetry axis, the reflected component has
the additional factor \(N^{-y}\). The uniform tail theorem makes both
effects quantitative, leaving a normalised modulus gap of \(3/40\).

The Gaussian smoothing is necessary to make this description exact.
The factor \(e^{t(\log n)^2/4}\) would make an unsmoothed positive-heat
Dirichlet series divergent. The completed contour split inserts the
error-function transition and supplies an absolute convergence proof
together with a controlled gamma-curvature remainder.

\subsection*{Why the marked quartet does not protect the other zeros}

The combined vertical force of a conjugate pair changes sign on the
circle centred at its real part whose radius is its imaginary height.
Equation~\eqref{eq:pairforce} gives this geometry exactly. Outside the
circle, the pair's contribution is nonpositive. The compact inner and
outer counts prove that every unmarked zero stays outside the two
relevant circles until the remainder has collapsed.

At a highest unmarked upper zero, its own conjugate contributes a
decrease of two to the squared-height derivative. The other unmarked
zeros contribute nonpositive vertical force there, and the disk geometry
gives the same sign for the marked pairs. Thus the maximal unmarked
squared-height envelope decreases at rate at least two; the polynomial
approximation argument transfers that comparison to the entire flow.
An initial height
\(B=1/4\) therefore requires at most \(B^2/2=1/32\) units of heat
time to reach the real axis. This accounts for the exact clock
\(219/800+1/32=61/200\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.85cm,y=1.85cm,>=stealth,font=\small]
 \fill[gray!12] (-1.75,0) rectangle (1.75,1.4);
 \fill[white] (0,0) -- (1,0) arc[start angle=0,end angle=180,radius=1] -- cycle;
 \draw[densely dashed] (0,0) circle[radius=1];
 \draw[->] (-1.85,0) -- (1.95,0) node[right] {$x-a$};
 \draw[->] (0,-1.22) -- (0,1.58) node[above] {$y$};
 \fill (0,1) circle[radius=0.025] node[above right] {$a+ib$};
 \fill (0,-1) circle[radius=0.025] node[below right] {$a-ib$};
 \draw[->,thick] (-1.35,0.85) -- (-1.35,0.48);
 \draw[->,thick] (1.35,0.85) -- (1.35,0.48);
 \draw[->,thick] (-0.43,0.24) -- (-0.43,0.49);
 \node[align=center] at (0.43,0.28) {$V_y>0$};
 \node[align=center] at (-1.05,1.2) {$V_y\le0$};
 \node[below] at (-1,0) {$-b$};
 \node[below] at (1,0) {$b$};
\end{tikzpicture}
\caption{The sign of the vertical velocity $V_y$ contributed by one marked
conjugate pair, in coordinates centred at $a$.
For $y>0$, formula~\eqref{eq:pairforce} is nonpositive outside
$(x-a)^2+y^2<b^2$ and positive inside. The arrows indicate signs,
not velocity magnitudes. The contour certificates keep every unmarked
zero outside this disk and its reflected counterpart until $61/200$.}
\label{fig:pairgeometry}
\end{figure}

\subsection*{What the computation supplies}

The last collision is a local two-variable problem. Its identification
as the Newman constant requires a global accounting of all other zeros.
The low contour, the validated finite bridge, and the analytic tail
provide that accounting at one exact earlier time. Universal heat-flow
contraction then converts it into the last-collision statement.

The result concerns the particular function \eqref{eq:Q} and the
normalisation \eqref{eq:normalization}. Its positive threshold shows
that the completed theta structure and functional-equation symmetry
of this function permit nonreal zeros before a positive time. The
proof does not transfer this value, or its coefficient estimates,
to the Riemann zeta function or to another Epstein zeta function.

\section{Certificates, reproducibility and verification scope}\label{sec:repro}

The companion package contains the exact source, input tables and
receipts needed to reproduce the finite assertions. The analytic
arguments are part of this manuscript. The reported decimal values
are summaries of outward bounds; exact integer, rational or interval
fields in the certificates are the proof data.

\subsection{Certificate map}

The retained mathematical certificates are supplied beneath
\suppfile{evidence/counterfeit_q/} in the companion archive. The simplified
collision certificate is \suppfile{JOURNAL_COLLISION_RECEIPT.json} at its root.
The file \suppfile{CERTIFICATE_INDEX.json} records full relative paths, SHA-256
hashes and the manuscript statements that each certificate supports.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.38\linewidth}>{\raggedright\arraybackslash}p{0.38\linewidth}@{}}
\toprule
Identifier & Assertion & Arithmetic or analytic basis\\
\midrule
C01 & Initial zero strip $|\operatorname{Im}z|<7/5$
 & Exact prime sum and explicit infinite tail\\
C02 & Unique nondegenerate collision in the stated box
 & Directed intervals and an integer preconditioner\\
C03 & One marked zero in the low rectangle
 & Directed interval Taylor bounds and winding\\
C04 & Two zeros in each fixed disk for every required time
 & Space--time Taylor enclosures\\
C05 & Heated functional-equation error $<1/20$
 & Analytic majorants and directed scalar checks\\
C06 & Uniform arithmetic margin $>1/8$
 & Exact lattice coefficients, intervals and Abel tails\\
C07 & Shifted quadrature error $<1/1000$
 & Analytic strip norms and omitted-node bounds\\
C08 & $393217$ shifted kernel enclosures
 & Directed MPFR arithmetic and modular theta series\\
C09 & Empty finite bridge; winding zero
 & Bounded binary64 transform, interpolation and exact winding\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Arithmetic assumptions and replay}

The kernel enclosures use MPFR with explicit directed rounding
\cite{MPFR2007}. The finite transform uses a stated radix-2 algorithm
in IEEE binary64, without fast-math transformations. Its proof does not
treat an ordinary floating-point FFT as exact: kernel interval radii,
twiddle generation, products, sums, interpolation and contour homotopy
all have explicit allowances, using the standard floating-point model
\cite[Chapter~24]{Higham2002}. The stored polygon vertices are dyadic
rationals; ray-crossing signs are certified by a safe floating-point
filter with an exact rational fallback.

The checked environment used Python 3.12.16, NumPy 2.3.5, mpmath 1.3.0,
SymPy 1.14.0, MPFR 4.2.2 and a C++17 compiler on 64-bit Linux. The supplementary
\suppfile{REPRODUCIBILITY.txt} specifies the commands, the required
acceptance tests and the distinction between regenerating the interval
kernel and reusing its archived enclosures. A full replay should be
performed in a fresh working copy because the original verifier scripts
write receipts beside their sources. Elapsed-time fields are diagnostic;
the inequalities, counts and source identities determine acceptance.

\subsection{Data and assistance statement}

The manuscript and reproducibility archive are identified by
\doi{10.5281/zenodo.24741562}.
The public companion archive contains the manuscript source and the
mathematical supplement needed to reproduce the finite assertions.
Internal working notes and review correspondence are omitted. Their
original relative paths and SHA-256 hashes are recorded as withheld
entries in \suppfile{PUBLICATION_MANIFEST.json}, which distinguishes
retained original proof material from publication-specific files.
The checksums of the supplied files are listed in
\suppfile{SHA256SUMS.txt}. The current proof status and exact dependency
map are given in \suppfile{CURRENT_STATUS.json} and
\suppfile{CERTIFICATE_INDEX.json}; the replay instructions are in
\suppfile{REPRODUCIBILITY.txt}.

OpenAI ChatGPT and Anthropic Claude were used in mathematical development,
code generation, checking and preparation of the manuscript. The author
is responsible for the mathematical statements, proofs, code and
conclusions. The claims rest on the arguments and reproducible
certificates presented here.

\appendix

\section{The theta kernel and the initial strip}\label{app:structure}

This appendix supplies the analytic details used in the proof. Computational
certificates are used only for the explicitly identified finite inequalities.
Put
\begin{gather*}
 q(m,n)=m^2+mn+4n^2,\qquad c=\frac{2\pi}{\sqrt{15}},\\
 r(k)=\#\{(m,n)\in\mathbb Z^2:q(m,n)=k\},\qquad a_k=\frac{r(k)}2.
\end{gather*}
The positive-definite matrix of \(q\) has determinant \(15/4\). If it is
divided by \(\sqrt{15}/2\), the resulting matrix \(B\) has determinant
one and satisfies \(B^{-1}=J^{\mathsf T}BJ\), where
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
preserves \(\mathbb Z^2\). Poisson summation therefore gives
\begin{equation}
 \Theta(v):=\sum_{m,n\in\mathbb Z}e^{-cq(m,n)v}
       =v^{-1}\Theta(1/v),\qquad \re v>0.\label{app:thetaFE}
\end{equation}
Hence \(T(u)=e^u\Theta(e^{2u})\) is even. Direct differentiation yields
\begin{align}
 \Phi(u)&=\frac{T''(u)-T(u)}2\notag\\
 &=\sum_{k\ge1}r(k)\,2ck e^{3u}(ck e^{2u}-2)e^{-ck e^{2u}}.
 \label{app:kernel}
\end{align}
The series and all its derivatives converge locally uniformly for
\(|\im u|<\pi/4\). In particular \(\Phi\) is even, holomorphic in that
strip and real on the real axis.

For \(\re s>1\), Mellin transformation gives
\[
 \int_0^\infty(\Theta(v)-1)v^{s-1}\,\dd v
       =2c^{-s}\Gamma(s)Q_{15}(s).
\]
With \(D=v\partial_v\), integration by parts applies the multiplier
\(s(s-1)\) when \(D^2+D\) acts on \(\Theta\). The boundary terms vanish
in this half-plane. The transformed integral after differentiation
continues to an entire function. Since
\(\Phi(u)=2e^u(D^2+D)\Theta(e^{2u})\), the substitution \(v=e^{2u}\)
and then evenness give
\begin{equation}
 C\!\left(\frac{1+\ii z}{2}\right)
   =\frac12\int_{\mathbb R}\Phi(u)e^{\ii zu}\,\dd u
   =\int_0^\infty\Phi(u)\cos(zu)\,\dd u.\label{app:kernelidentity}
\end{equation}
This also verifies the factor \(s(s-1)\) and the time normalisation.

\subsection{Growth and the actual heat operator}\label{app:growth}

Completing the square in \(q\) gives
\[
 q(m,n)=(m+n/2)^2+15n^2/4,
 \qquad r(k)\le8\sqrt{k/15}+2\le6k.
\]
Use \(8/5<c<2\). For \(u=x+\ii\eta\), \(x\ge0\), and
\(|\eta|\le1/4\), one has \(c\cos(2\eta)>1\). The \(k\)-th summand
in \eqref{app:kernel} has absolute value at most
\(96k^3e^{5x-ke^{2x}}\). Since
\[
 \sum_{k\ge1}k^3(3/8)^{k-1}=\frac{10816}{625},\qquad
 e^{-1}<3/8,\qquad 96\cdot\frac{10816}{625}<2000,
\]
evenness and conjugation prove
\begin{equation}
 |\Phi(x+\ii\eta)|\le2000e^{5|x|-e^{2|x|}}
       \qquad(|\eta|\le1/4).\label{app:kernelmajorant}
\end{equation}
Consequently, for every real \(t\),
\begin{equation}
 H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\,\dd u
 \label{app:alltimekernel}
\end{equation}
is a real even entire function. On bounded real time intervals it is
analytic jointly in \(t\) and \(z\), and differentiation under the
integral gives \(\partial_tH_t=-\partial_z^2H_t\).

For completeness, split the integral at \(U=\log(2+|z|)\). On
\([0,U]\), its absolute exponent is
\(O(|z|\log(2+|z|)+\log^2(2+|z|))\). For \(u>U\), the negative term
\(-e^{2u}\) dominates \((|z|+5)u+|t|u^2\), after increasing a fixed
constant to cover bounded \(|z|\). Thus, for every \(\epsilon>0\),
\begin{equation}
 |H_t(z)|\le \exp\{C_\epsilon(1+|z|)^{1+\epsilon}\},
 \label{app:orderbound}
\end{equation}
uniformly on each bounded time interval. Its order is therefore at most
one. No \(H_t\) is identically zero: \(e^{tu^2}\Phi(u)\) is an integrable,
nonzero Fourier kernel, and uniqueness of the Fourier transform applies.
For example its first theta term dominates for sufficiently large positive
\(u\), so the kernel is nonzero.

For \(\tau\ge0\), absolute Fubini in \eqref{app:alltimekernel} and the
Gaussian integral establish the genuine semigroup identity
\begin{equation}
 H_{t+\tau}(z)=\frac1{\sqrt\pi}\int_{\mathbb R}e^{-v^2}
                   H_t(z+2\ii\sqrt\tau\,v)\,\dd v.
 \label{app:semigroup}
\end{equation}
The inner Gaussian average of \(\cos((z+2\ii\sqrt\tau v)u)\) is
\(e^{\tau u^2}\cos(zu)\). The double-exponential kernel bound justifies
this computation. In the \(s\)-coordinate the same identity is
\begin{equation}
 C_t(s)=\frac1{\sqrt{\pi t}}\int_{\mathbb R}e^{-v^2/t}C(s+v)\,\dd v
       \qquad(t>0).\label{app:realheat}
\end{equation}
Neither formula depends on a formal infinite differential-operator series.

\subsection{The phase certificate at zero heat time}\label{app:initialstrip}

Here is the analytic implication behind the initial-strip certificate.
Write \(A(s)=\zeta(s)L(s,\chi_{-15})\) and
\(B(s)=L(s,\chi_{-3})L(s,\chi_5)\). Both are nonzero for \(\re s>1\).
Comparison of their absolutely convergent Euler products gives
\begin{equation}
 \frac{A(s)}{B(s)}=
 \prod_{p\in\{3,5\}}\frac{1+p^{-s}}{1-p^{-s}}
 \prod_{\substack{p\ \mathrm{prime}\\p\equiv2,8\pmod {15}}}
       \left(\frac{1+p^{-s}}{1-p^{-s}}\right)^2.
 \label{app:Eulerratio}
\end{equation}
Indeed, for \(p\nmid15\), the local quotient is
\((1-\chi_{-3}(p)p^{-s})(1-\chi_5(p)p^{-s})/
 ((1-p^{-s})(1-\chi_{-15}(p)p^{-s}))\). It differs from one precisely
when both characters equal \(-1\), namely in the residue classes
\(2,8\pmod {15}\). The factors at \(3\) and \(5\) are those displayed.

For \(|w|\le r<1\), the branch of
\(\log((1+w)/(1-w))\) that vanishes at zero satisfies
\[
 \left|\im\log\frac{1+w}{1-w}\right|\le2\arctan r.
\]
One can see this directly from
\(\arg((1+re^{\ii\theta})/(1-re^{\ii\theta}))
 =\arctan(2r\sin\theta/(1-r^2))\).
The imaginary part of the summed logarithm in \eqref{app:Eulerratio}
is therefore bounded, for \(\re s\ge6/5\), by
\begin{equation}
 P=2\arctan(3^{-6/5})+2\arctan(5^{-6/5})
       +4\sum_{p\equiv2,8\ (15)}\arctan(p^{-6/5}).
 \label{app:phasesum}
\end{equation}
The finite part through \(10^7\) and the remaining part have certified
rational upper bounds below, respectively,
\(3.023624036924512\) and \(0.106161922763773\). Thus
\begin{equation}
 P<3.129785959688285<\frac{314159}{100000}<\pi.
 \label{app:phasecertificate}
\end{equation}
The exact verifier obtains an upper bound \(k/10^{15}\) for
\(n^{-j/5}\) by the integer comparison
\((k-1)^5n^j\le10^{75}<k^5n^j\). It uses
\(\arctan r\le r-r^3/3+r^5/5\) on \([0,1]\). For each omitted
residue class with first integer \(n_a>10^7\), the decreasing-integral
bound gives
\[
 \sum_{k\ge0}(n_a+15k)^{-6/5}
 \le n_a^{-6/5}+\frac13n_a^{-1/5},
 \qquad n_2=10000007,\quad n_8=10000013.
\]
Finally Machin's formula
\(\pi=16\arctan(1/5)-4\arctan(1/239)\), with alternating rational
bounds, verifies the last inequality in \eqref{app:phasecertificate}.
All finite sieve and root comparisons are integer operations.

It follows that \(A(s)/B(s)\ne-1\), so
\(Q_{15}(s)=(A(s)+B(s))/2\ne0\) on \(\re s\ge6/5\).
The gamma multiplier has no zeros there. Functional symmetry then puts
every zero of \(C\) in \(-1/5<\re s<6/5\), or equivalently every zero
of \(H_0\) in \(|\im z|<7/5\). The ordinary strip contraction, proved
in Appendix~\ref{app:motion}, gives
\begin{equation}
 H_{219/800}(z)=0\quad\Longrightarrow\quad
 |\im z|^2\le\frac{49}{25}-2\frac{219}{800}
             =\frac{113}{80}<\left(\frac{61}{50}\right)^2.
 \label{app:outerstrip}
\end{equation}

\section{An explicit heated approximate functional equation}\label{app:afe}

Throughout this appendix set
\begin{gather*}
 t=\frac{219}{800},\quad a=\frac t4,\quad d_*=\frac1{10},\quad
 \sigma_1=\frac65,\\
 \gamma(s)=s(s-1)c^{-s}\Gamma(s),\qquad
 \alpha(s)=\frac1{s-1}-\log c+\psi(s+1).
\end{gather*}
For \(\im s\ne0\) put
\begin{align}
 M_t(s)&=\gamma(s)e^{t\alpha(s)^2/4},&
 F(w)&=\tfrac12\operatorname{erfc}(-w/2),\notag\\
 S_t(s)&=\sum_{n\ge1}a_n n^{-s-t\alpha(s)/2}
             e^{t(\log n)^2/4}F(\alpha(s)-\log n).
 \label{app:AFEdefinitions}
\end{align}
The logarithmic derivative is single-valued and meromorphic; in particular
no incompatible logarithm branches occur in the reflected terms.

\begin{proposition}[Effective approximation]\label{app:AFEtheorem}
Let \(N=T/c\ge22000\), \(T>0\), \(1/4\le y\le61/50\), and
\(s=(1+y)/2+\ii T\). Then the sums in \eqref{app:AFEdefinitions}
converge absolutely and
\begin{equation}
 C_t(s)=M_t(s)S_t(s)+M_t(1-s)S_t(1-s)+E_t(s)+E_t(1-s),
 \label{app:AFE}
\end{equation}
where
\begin{equation}
 \frac{|E_t(s)|+|E_t(1-s)|}{|M_t(s)|}<\frac1{20},\qquad
 \left|\frac{M_t(1-s)}{M_t(s)}\right|
       \le\frac{1001}{1000}N^{-y}.\label{app:AFEerror}
\end{equation}
For \(-11/100\le\sigma\le111/100\),
\begin{equation}
 |\alpha(\sigma+\ii T)-\log N-\ii\pi/2|\le5/T.
 \label{app:alphabound}
\end{equation}
\end{proposition}

\subsection{Exact splitting and absolute interchange}

An elementary lattice count, subtracting the origin and dividing by two,
gives
\[
 A(u):=\sum_{n\le u}a_n
 \le\frac4{\sqrt{15}}u+\left(1+\frac2{\sqrt{15}}\right)\sqrt u.
\]
Partial summation consequently yields
\begin{equation}
 Q_{15}(6/5)\le\frac65\left\{\frac{4/\sqrt{15}}{1/5}
       +\frac{1+2/\sqrt{15}}{7/10}\right\}<9.
 \label{app:Qnine}
\end{equation}
Positivity implies \(|Q_{15}(w)|<9\) for \(\re w\ge6/5\).

For any \(d>0\), define
\[
 I(s)=\frac1{2\pi\ii}\int_{\re w=d}C(s+w)e^{w^2}\frac{\dd w}{w}.
\]
The Gaussian and the order-one growth permit shifting between positive
lines. Shifting from \(d\) to \(-d\) crosses the residue \(C(s)\).
The substitution \(w\mapsto-w\) and \(C(s)=C(1-s)\) therefore give
\(C(s)=I(s)+I(1-s)\). Real heat convolution yields
\begin{equation}
 C_t(s)=I_t(s)+I_t(1-s),\qquad
 I_t(s)=\frac1{\sqrt{\pi t}}\int_{\mathbb R}e^{-v^2/t}I(s+v)\,\dd v.
 \label{app:exactsplit}
\end{equation}

Write \(s=\sigma+\ii T\), \(d_0=6/5-\sigma\), and use the line
\(w=d(v)+\ii\xi\), where
\[
 d(v)=\max(d_*,d_0-v),\qquad u(v)=v+d(v)\ge d_0.
\]
Then \(b=\sigma+u(v)\ge6/5\), and the Dirichlet series is absolutely
convergent along every integration line. An explicit majorant is
\[
 |\gamma(b+\ii(T+\xi))|\le(b+1+T+|\xi|)e^{1+b^2},\qquad
 \left|\frac{e^{w^2}}w\right|\le d_*^{-1}e^{d(v)^2-\xi^2}.
\]
Here \(|\Gamma(b+1+\ii Y)|\le\Gamma(b+1)\le e^{1+b^2}\), by log
convexity between factorials. On the branch \(d=d_*\), \(b\) grows
linearly with \(v\); on the other branch, \(b=6/5\) and
\(d=d_0-v\). The total quadratic coefficient in \(v\) is
\(1-1/t<0\) on either branch. Together with \eqref{app:Qnine}, these
bounds justify all contour, series and heat-integral interchanges.

Replace \(\gamma(s+v+w)\) by \(\gamma(s)e^{\alpha(s)(v+w)}\).
The replacement is absolutely integrable by the same argument. For
\(\beta=\alpha(s)-\log n\),
\[
 \frac1{2\pi\ii}\int_{\re w=d}e^{w^2+\beta w}\frac{\dd w}{w}
     =F(\beta),\qquad
 \frac1{\sqrt{\pi t}}\int_{\mathbb R}e^{-v^2/t+\beta v}\,\dd v
     =e^{t\beta^2/4}.
\]
The first identity follows by differentiating in \(\beta\), evaluating
the resulting Gaussian integral, and using the value \(1/2\) at zero;
analytic continuation covers complex \(\beta\). Thus the replacement
is precisely \(M_t(s)S_t(s)\). The residual defines \(E_t(s)\), proving
\eqref{app:AFE}. For large \(n\), the error-function bound gives decay
\(\exp\{-(1-t)(\log n)^2/4+O(\log n)\}\), so the smoothed sums are
absolutely convergent.

\subsection{Logarithmic slope, curvature and reflection}

For \(\re z>0\), Euler summation for the digamma function gives
\[
 \psi(z)=\log z-\frac1{2z}
       +\int_0^\infty\frac{B_1(\{x\})}{(z+x)^2}\,\dd x,
 \qquad |B_1|\le\frac12.
\]
The sign convention for \(B_1\) does not affect the bound. For the
specified \(\sigma\) and \(T>35000\), the four errors from replacing
\(\alpha(\sigma+\ii T)\) by \(\log(T/c)+\ii\pi/2\) are at most
\[
 \frac{211}{100T},\quad\frac1T,\quad\frac1{2T},\quad\frac\pi{4T}.
\]
Their sum is below \(5/T\), proving \eqref{app:alphabound}. Put
\[
 L=\log N,\quad\ell_\pm=L\pm5/T,\quad B_0=\pi/2+5/T.
\]
For \(\re(z+1)>0\), the trigamma series gives
\[
 |\psi'(z+1)|\le\frac1{Y^2}+\frac\pi{2Y},\qquad Y=|\im z|.
\]
On the straight segment from \(s\) to \(s+u+\ii\xi\), where
\(u\ge d_0\) and \(|\xi|\le T/2\), this implies
\[
 |(\log\gamma)''|\le8/T^2+\pi/T<4/T.
\]
There are no zeros or poles of \(\gamma\) on this segment. Taylor's
integral remainder therefore gives, with \(\eta=2/T\),
\begin{equation}
 \left|\frac{\gamma(s+u+\ii\xi)}
 {\gamma(s)e^{\alpha(s)(u+\ii\xi)}}-1\right|
 \le\eta(u^2+\xi^2)e^{\eta(u^2+\xi^2)}.
 \label{app:curvatureremainder}
\end{equation}
This holds for arbitrarily large positive \(u\).

Let \(\sigma_\pm=(1\pm y)/2\) and
\(U=\sqrt{L^2+\pi^2/4}+5/T\). Integration of \(\re\alpha\) along
the horizontal segment gives a gamma ratio at most
\(N^{-y}e^{5y/T}\). The sharper curvature bound on that segment is
\(|\alpha'|\le2/T^2+\pi/(2T)<2/T\), so
\(|\alpha_-^2-\alpha_+^2|\le4yU/T\). Conjugation handles \(1-s\),
and hence
\begin{equation}
 \left|\frac{M_t(1-s)}{M_t(s)}\right|
 \le N^{-y}e^{y(5+tU)/T}\le\frac{1001}{1000}N^{-y}.
 \label{app:reflectedratio}
\end{equation}
For the last inequality use \(L/T<1/3500\), \(T>35000\),
\(U\le L+2+1/7000\), and \(y\le61/50\). The exponent is below
\(3/10000\), whose exponential is less than \(1001/1000\).

\subsection{Closed error envelopes on the near contour}

Let \(b_0=1-\eta\), \(D=1-t\eta\), and set
\[
 K_0=\sqrt{\frac\pi{b_0}}e^{B_0^2/(4b_0)},\qquad
 V_\xi=\frac1{2b_0}+\frac{B_0^2}{4b_0^2},\qquad
 m=\frac{t(\ell_++2\eta d_*)}{2D}.
\]
Using \eqref{app:curvatureremainder}, extending the nonnegative majorant
in \(\xi\) to the full real line, and completing the \(v\)-squares on
the two branches bounds the near-contour error by
\begin{equation}
 \frac{|E_{\rm near}(s)|}{|M_t(s)|}
 \le\frac{9\eta K_0}{2\pi d_*}e^{-a(\ell_-^2-B_0^2)}
                  \{J_++J_-(d_0)\},\label{app:Gaussianerror}
\end{equation}
where
\begin{align*}
 J_+&=\frac{\exp\{d_*^2+\ell_+d_*+\eta d_*^2
                   +t(\ell_++2\eta d_*)^2/(4D)\}}{\sqrt D}
       \left\{(m+d_*)^2+\frac{t}{2D}+V_\xi\right\},\\
 J_-(d)&=\frac{e^{d\ell_++\eta d^2+d^2/(1-t)}}{\sqrt{1-t}}
                       (d^2+V_\xi).
\end{align*}
For \(J_+\), the tilted Gaussian has mean \(m\) and variance
\(t/(2D)\); for \(J_-\), \(u=d_0\) is fixed. Each branch is extended
to all real \(v\) only after a nonnegative majorant has been obtained.
No identity on the opposite branch is assumed.

The following two elementary functions dominate
\eqref{app:Gaussianerror}:
\begin{align}
 P(N)&=\frac{120}{T}N^{1/10}
           \left\{\frac9{400}(L+1)^2+\frac{51}{40}\right\},\notag\\
 R(N,d)&=\frac{136}{T}\left(d^2+\frac98\right)
                     e^{d^2/(1-t)+dL-aL^2},\label{app:PR}
\end{align}
so that \(|E_{\rm near}(s)|/|M_t(s)|\le P(N)+R(N,d_0)\).
Here are explicit allowances establishing the rounded constants.
For \(N\ge22000\),
\[
 T>35000,\quad L>9,\quad L^2/T<1/350,\quad L/T<1/3500.
\]
Both ratios on the left decrease with \(N\). Put
\(\eta_0=1/17500\), \(e_0=1/7000\), \(D_0=1-t\eta_0\), and
\(B_*=393/250\). Direct scalar inequalities give
\begin{gather*}
 K_0<33/10,\quad V_\xi<9/8,\quad e^{aB_0^2}<6/5,\quad
 t/(2D)<7/50,\\
 (m+d_*)^2<\tfrac9{400}(L+1)^2,\qquad
 t/(2D)+V_\xi<51/40.
\end{gather*}
After extracting \(N^{d_*}\) from \(J_+e^{-a\ell_-^2}\), the
remaining exponential and determinant factor is bounded by
\[
 \frac{\exp(d_*^2+d_*e_0+\eta_0d_*^2+J_0)}{\sqrt{D_0}}
       <\frac{1011}{1000},\quad
 J_0=\frac a{D_0}\left\{\frac t{175}+\frac1{175}
             +\frac1{4375}+(e_0+2\eta_0d_*)^2\right\}.
\]
This follows by expanding the square, using
\(t\eta L^2\le t/175\), \(4(5/T)L\le1/175\), and
\(4\eta d_*L\le1/4375\). For \(J_-\) the analogous factor is
\[
 \exp\left\{\frac{2a}{700}+\frac{131/100}{7000}
                         +\eta_0(131/100)^2\right\}<\frac{1001}{1000}.
\]
Finally \(\sqrt{1-t}>17/20\) and \(\pi>31/10\), and
\[
 \frac{900}{31}\frac{33}{10}\frac65\frac{1011}{1000}<120,
 \qquad
 \frac{900}{31}\frac{33}{10}\frac65\frac{1001}{1000}\frac{20}{17}<136.
\]
These inequalities prove \eqref{app:PR} with outward slack. The companion
scalar verifier evaluates the displayed inequalities with directed
intervals; they do not require evaluations of \(Q_{15}\) or of its zeros.

\subsection{The far contour}

For \(|\xi|>T/2\), bound the true gamma factor and its linear replacement
separately. Write \(\mathbb E_v\) for normalised integration against
\(e^{-v^2/t}\). The elementary gamma majorant already used above gives
\begin{align*}
 \mathbb E_v[e^{d(v)^2+1+b(v)^2}]&<200,\\
 \mathbb E_v[e^{d(v)^2+1+b(v)^2}(b(v)+1+T)]&<200(T+4).
\end{align*}
For explicit verification, the two zeroth-moment bounds are
\[
 Z_+=\frac{e^{1+d_*^2+(121/100)^2/(1-t)}}{\sqrt{1-t}},\qquad
 Z_-=\frac{e^{1+(6/5)^2+(131/100)^2/(1-t)}}{\sqrt{1-t}},
 \qquad Z_++Z_-<200.
\]
On the positive branch, the tilted bound for \(b+1\) is
\(221/100+\mu+\nu<4\), where
\(\mu=t(121/100)/(1-t)\) and
\(\nu=\sqrt{t/(2(1-t))}\). On the negative branch \(b+1=11/5<4\).

The reflection formula
\(\Gamma(s+1)\Gamma(2-s)=-\pi s(s-1)/\sin\pi s\) gives a sufficient
normalisation bound. In the whole \(\sigma\)-range,
\(|\Gamma(2-s)|\le\Gamma(2-\sigma)<4\),
\(|\sin\pi s|\le e^{\pi T}\), \(c^{-\sigma}\ge1/4\), and
\(|s|,|s-1|\ge T\). Thus
\(|\gamma(s)|\ge e^{-\pi T}\), while the heat factor has modulus
at least \(1/2\). Therefore \(|M_t(s)|\ge e^{-\pi T}/2\).
Using
\[
 \int_{|\xi|>T/2}e^{-\xi^2}\,\dd\xi\le\frac2T e^{-T^2/4},\qquad
 \int_{|\xi|>T/2}|\xi|e^{-\xi^2}\,\dd\xi=e^{-T^2/4},
\]
the normalised true-gamma tail is at most
\(30000e^{-T^2/4+\pi T}<e^{-T^2/5}\).

For the linear term, \(|\im\alpha|<2\) gives
\(e^{-\xi^2-\xi\im\alpha}\le e^{-\xi^2/2}\) on this tail, with
integral at most \((4/T)e^{-T^2/8}\). The remaining normalised
\(v\)-integral is at most \(2N^{1/10}+10000\le3T\).
For its negative branch, this uses \(d\ell-a\ell^2\le d^2/t\) and
\[
 \frac{6/5}{\sqrt{1-t}}\exp\left\{\frac{(131/100)^2}{t}
       +\frac{(131/100)^2}{1-t}+\frac1{1000}\right\}<10000.
\]
The positive branch is less than \(2N^{1/10}\).
Thus the normalised linear tail is below
\(200e^{-T^2/8}<e^{-T^2/9}\). Each bound is less than \(10^{-1000}\)
for \(T>35000\). With \eqref{app:reflectedratio}, the paired far error
is less than \(10^{-999}\).

\subsection{Uniform pairing and monotonicity}

For the dominant component, \(d_+=7/10-y/2\le23/40\), and
\(R(N,d)\) increases with \(d>0\). For the reflected component
\(d_-=7/10+y/2\), and the logarithmic \(y\)-derivative of
\(N^{-y}R(N,d_-)\) is
\[
 -\frac L2+\frac{d_-}{1-t}+\frac{d_-}{d_-^2+9/8}<0.
\]
Indeed \(L>9\), \(d_-\le131/100\), and the positive terms total
less than \(23/10\). The complete near-contour error is therefore
bounded by
\begin{equation}
 W(N)=P(N)\left(1+\frac{1001}{1000}N^{-1/4}\right)
       +R(N,23/40)+\frac{1001}{1000}N^{-1/4}R(N,33/40).
 \label{app:W}
\end{equation}
Every summand decreases on \(N\ge22000\). For \(R\), the relevant
exponent is \((d-1)L-aL^2\), where both fixed values of \(d\) are
less than one. For \(P\), the factor \(e^{-9L/10}\) dominates the
logarithmic derivative of its positive quadratic, which is at most
\(2/(L+1)<1/5\). A directed evaluation gives
\[
 \begin{aligned}
 0.04835363683983836906403&<W(22000),\\
 W(22000)&<0.04835363683983836906404.
 \end{aligned}
\]
In particular \(W(N)<49/1000\). Adding \(10^{-999}\) proves
\eqref{app:AFEerror}, completing Proposition~\ref{app:AFEtheorem}.

\section{Uniform dominance of the smoothed arithmetic sums}\label{app:arithmetic}

The estimate in this appendix is uniform over all height phases. It uses
only absolute coefficient sums, with exact enumeration for the finite part
and analytic bounds for every omitted coefficient and every unbounded
parameter range.

\begin{proposition}[Arithmetic dominance]\label{app:ariththeorem}
Let \(t=219/800\), \(B=1/4\), \(Y=61/50\), \(\delta=1/7000\),
\(N\ge30000\), \(L=\log N\), and \(B\le y\le Y\). Suppose
\[
 |\re\alpha_\pm-L|\le\delta,\qquad
 \bigl||\im\alpha_\pm|-\pi/2\bigr|\le\delta.
\]
For arbitrary real \(T_\pm\), define
\[
 S_\pm=\sum_{n\ge1}a_n n^{-(1\pm y)/2-\ii T_\pm}
      e^{t(\log n)^2/4-(t/2)\alpha_\pm\log n}
      F(\alpha_\pm-\log n).
\]
If \(|\rho|\le(1001/1000)N^{-y}\), then
\begin{equation}
 |S_+-1|+|\rho S_-|<\frac78,
 \qquad |S_++\rho S_-|>\frac18.\label{app:arithclaim}
\end{equation}
\end{proposition}

\subsection{Lattice counting and the common tail estimate}

On the unit lattice cell \(|v_1|,|v_2|\le1/2\), one has
\(q(v_1,v_2)\le3/2\). The triangle inequality for the norm
\(\sqrt q\) places the union of unit cells centred at lattice points
with \(q\le u\) in the ellipse \(q\le(\sqrt u+\sqrt{3/2})^2\).
Its area is \((2\pi/\sqrt{15})(\sqrt u+\sqrt{3/2})^2\). Subtracting
the origin and dividing by two gives
\begin{equation}
 A(u)\le\frac\pi{\sqrt{15}}(\sqrt u+\sqrt{3/2})^2-\frac12
          \le\frac56u\qquad(u\ge10000).\label{app:Abound}
\end{equation}
The rational comparison for the last step is
\[
 \frac{2200}{2709}\left(1+\frac{49}{4000}\right)^2<\frac56,
\]
using \(\pi<22/7\), \(\sqrt{15}>387/100\) and
\(\sqrt{3/2}<49/40\).

At \(K=1500000\), exact integer enumeration gives
\begin{equation}
 A(K)=1216714.\label{app:AK}
\end{equation}
An exhaustive enumeration rectangle follows from
\(|n|\le\sqrt{4K/15}\) and
\(|m|\le\sqrt K+|n|/2\). The parity check \(r(k)\equiv0\pmod2\)
and \(a_1=1\) are also exact.

Let \(C_0=5/6\). For a positive decreasing \(f\) on \([K,\infty)\)
that tends to zero, Stieltjes integration by parts and
\eqref{app:Abound} show
\begin{equation}
 \sum_{n>K}a_nf(n)\le(C_0K-A(K))f(K)
                          +C_0\int_K^\infty f(u)\,\dd u.
 \label{app:Abelsum}
\end{equation}
Every tail below reduces to
\(f(u)=\exp(-\alpha\log^2u+(\beta-1)\log u+d)\), where
\(\alpha>0\). Write
\(V=Kf(K)\) and \(\kappa=2\alpha\log K-\beta\). If \(\kappa>0\),
concavity of \(-\alpha v^2+\beta v\) at \(v=\log K\) gives
\begin{equation}
 \int_K^\infty f(u)\,\dd u\le V/\kappa,\qquad
 \sum_{n>K}a_nf(n)\le
       \left(C_0-\frac{A(K)}K+\frac{C_0}{\kappa}\right)V.
 \label{app:GaussianAbel}
\end{equation}
The positivity of every \(\kappa\) used below is a directed interval
acceptance condition. It also implies the required monotonicity of \(f\).

\subsection{Explicit error-function bounds}

Put \(\beta_*=\pi/2+\delta\),
\(K_+=111/200\), and \(K_-=e^{\beta_*^2/4}/2\). Vertical integration
of \(F'(w)=e^{-w^2/4}/(2\sqrt\pi)\) gives, for real \(a\) and
\(|b|\le\beta_*\),
\begin{equation}
 |F(a+\ii b)|\le F(a)+K_+e^{-a^2/4}.
 \label{app:Fvertical}
\end{equation}
Here \(\tfrac12\operatorname{erfi}(\beta_*/2)<111/200\), verified by
its positive power series and a geometric remainder. Horizontal
integration from \(-\infty\), followed by the Gaussian Mills bound,
gives
\begin{align}
 |F(a+\ii b)|&\le e^{\beta_*^2/4}F(a)
                   \le K_-e^{-a^2/4} &&(a\le0),\label{app:Fnegative}\\
 |F(a+\ii b)|&\le\frac{e^{(\beta_*^2-a^2)/4}}{\sqrt\pi|a|}
                                                &&(a<0).
 \label{app:FMills}
\end{align}
The first real Gaussian tail bound used here is
\(F(a)\le\tfrac12e^{-a^2/4}\) for \(a\le0\).
The identity \(F(w)+F(-w)=1\) gives the corresponding estimates for
\(1-F(a+\ii b)\) when \(a>0\). In particular the \(n=1\) term has
uniform defect at most
\begin{equation}
 e_1=\frac{\exp\{(\beta_*^2-(\log30000-\delta)^2)/4\}}
           {\sqrt\pi(\log30000-\delta)}<10^{-11}.
 \label{app:firstdefect}
\end{equation}

\subsection{The two finite ranges in the height parameter}

For \(N\in[N_\ell,N_h]\), let \(\ell=\log N_\ell\),
\(h=\log N_h\), and \(\epsilon=(h-\ell)/2\). For each
\(n\le K\), the coefficient exponential is bounded using
\(\re\alpha\ge\ell-\delta\), whereas the argument of \(F\) lies
in a rectangle centred at
\((\ell+h)/2-\log n+\ii\pi/2\), of real half-width
\(\epsilon+\delta\) and imaginary half-width \(\delta\).
Complex conjugation permits a positive imaginary centre for both sums.

At grid points \(q_j=j/40+\ii\pi/2\), \(-200\le j\le440\),
the evaluator encloses
\begin{equation}
 F(q_j)=\frac12+\frac1{\sqrt\pi}\sum_{k=0}^{159}
       \frac{(-1)^k(q_j/2)^{2k+1}}{k!(2k+1)}+\mathcal E_j,
 \quad
 |\mathcal E_j|\le
 \frac{\sqrt{32}\,32^{160}}{\sqrt\pi\,160!\,321(1-32/161)}<10^{-40}.
 \label{app:Fseries}
\end{equation}
The bound follows because \(|q_j/2|^2<32\). For each exact \(n\),
choose a grid index with
\(|(\ell+h)/2-\log n-j/40|<1/80\); this inequality is independently
checked with directed intervals. Set
\[
 r=\epsilon+1/80+\delta,\qquad D=\epsilon+1/80+2\delta,
 \quad m_j=\max(|j/40|-r,0).
\]
The entire argument rectangle is then enclosed by
\begin{equation}
 |F(\alpha-\log n)|\le |F(q_j)|+
 D\frac{e^{(\beta_*^2-m_j^2)/4}}{2\sqrt\pi}.
 \label{app:Fcell}
\end{equation}
Indeed the derivative bound holds on the straight segment from the
centre to every point of the rectangle, and its length is at most the
sum of its real and imaginary displacements, namely \(D\).
Thus all finite sums are positive sums of explicitly enclosed terms.

For \(n>K\), \eqref{app:FMills} gives
\[
 |F(\alpha-\log n)|\le K_{\mathrm{tail}}e^{-(\log n-h-\delta)^2/4},\qquad
 K_{\mathrm{tail}}=\frac{e^{\beta_*^2/4}}{\sqrt\pi(\log K-h-\delta)}.
\]
The logarithmic Gaussian in \eqref{app:GaussianAbel}, after multiplication
by \(n^{-\sigma}e^{t\log^2n/4-t(\ell-\delta)\log n/2}\), has
\begin{equation}
 \alpha=\frac{1-t}{4},\quad
 \beta=1-\sigma+\frac{h-t\ell+(1+t)\delta}{2},\quad
 d=-\frac{(h+\delta)^2}{4}.
 \label{app:compacttailparameters}
\end{equation}
The two finite ranges are \([30000,33000]\) and \([33000,40000]\).
Their entire real intervals, rather than sampled values, are covered
by \eqref{app:Fcell} and \eqref{app:compacttailparameters}.

\subsection{The whole unbounded height range}

Set \(L_0=\log40000\) and \(v=\log n\). For \(v<L_0-\delta\),
\eqref{app:Fvertical} gives the envelope
\begin{equation}
 e^{tv^2/4-t(L_0-\delta)v/2}
       \left\{1+K_+e^{-(L_0-v-\delta)^2/4}\right\}.
 \label{app:positiveenvelope}
\end{equation}
For the remaining \(v\), split the allowed \(L\ge L_0\) at
\(L=v-\delta\). If \(L\le v-\delta\),
\eqref{app:Fnegative} gives
\[
 K_-\exp\{tv^2/4-t(L-\delta)v/2-(v-L-\delta)^2/4\}.
\]
Its exponent is concave in \(L\), with unconstrained maximum at
\((1-t)v-\delta\). The constrained maximum is therefore attained at
\(L_{\rm opt}=\max\{L_0,(1-t)v-\delta\}\), whenever this branch is
nonempty. On the branch \(L\ge v-\delta\), the bound
\(|F|\le1+K_+\) gives
\begin{equation}
 (1+K_+)e^{-tv^2/4+t\delta v}.
 \label{app:seconduniformenvelope}
\end{equation}
The maximum of these two explicit envelopes bounds each finite term.
Using the first envelope even when its branch is empty is an additional
positive upper allowance and cannot weaken the estimate.

For \(n>K\), the sum of their unrestricted maxima suffices:
\begin{equation}
 K_-e^{-t(1-t)v^2/4+t\delta v}
      +(1+K_+)e^{-tv^2/4+t\delta v}.
 \label{app:uniformtail}
\end{equation}
After multiplication by \(n^{-\sigma}\), each term is covered by
\eqref{app:GaussianAbel}. This proves a single estimate for every
\(N\ge40000\), including arbitrarily large heights.

\subsection{Uniformity in the strip height}

The dominant coefficient bound decreases as \(y\) increases. In the
reflected sum, the \(y\)-dependent factor is
\(n^{y/2}N^{-y}\), which decreases in \(y\) only when \(n\le N^2\).
Thus \(y=B\) is used on that part, and the remaining tail is bounded
separately at \(y=Y\). Let \(L_* =\log30000\) and
\[
 K_y=\frac{e^{\beta_*^2/4}}{\sqrt\pi(L_*-\delta)},\qquad
 \kappa_y=\frac{1-t}{2}L_*-\frac{1+Y}{2}
                             -\frac{1+t}{2}\delta>0.
\]
Applying \eqref{app:FMills} and \eqref{app:Abelsum} at the moving
cutoff \(N^2\), without using its negative \(A(N^2)\) term, gives
\begin{equation}
 E_y\le K_y C_0(1+1/\kappa_y)
      e^{-L_*^2/4+(1+(t+1/2)\delta)L_*}<10^{-7}.
 \label{app:heightcorrection}
\end{equation}
At \(v=2L\), the exponent simplifies to
\(-L^2/4+L+(t+1/2)\delta L-\delta^2/4\), independently of \(y\).
Dropping the last negative term gives the displayed bound. The exponent
decreases and the decay parameter increases for \(L\ge L_*\), which
proves the asserted uniformity.

Let \(P_+\) and \(P_-\) denote the bounded sums over \(n\ge2\),
including their respective Abel tails, at \(\sigma_+=5/8\) and
\(\sigma_-=3/8\). For each of the three ranges, a lower bound for
\(1-|S_+-1|-|\rho S_-|\) is
\begin{equation}
 m=1-e_1-P_+-\frac{1001}{1000}
       \{N_\ell^{-1/4}(1+e_1+P_-)+E_y\},
 \label{app:arithmargin}
\end{equation}
where \(N_\ell=40000\) for the unbounded range. The directed certificate
uses exact integer coefficients and 48-digit interval arithmetic for
\eqref{app:Fseries}--\eqref{app:arithmargin}. It gives the following
conveniently shortened strict lower bounds:
\begin{center}
\begin{tabular}{lc}
\toprule
Entire range & Certified lower bound for \(m\)\\
\midrule
\(30000\le N\le33000\) & \(0.14825\)\\
\(33000\le N\le40000\) & \(0.17052\)\\
\(N\ge40000\) & \(0.13923\)\\
\bottomrule
\end{tabular}
\end{center}
Every bound exceeds \(1/8\). This proves
Proposition~\ref{app:ariththeorem}.

Combining Propositions~\ref{app:AFEtheorem} and
\ref{app:ariththeorem} is legitimate because \(5/T<1/7000\) on
\(N\ge30000\), and the reflected multiplier satisfies their common
ratio bound. Consequently
\begin{equation}
 \frac{|C_t(s)|}{|M_t(s)|}>\frac18-\frac1{20}=\frac3{40}
 \quad\left(N\ge30000,\quad\frac14\le y\le\frac{61}{50}\right).
 \label{app:tailresult}
\end{equation}
The factor \(M_t(s)\) is nonzero in this range. Since \(|\re z|=2cN\),
the actual-function zero-free tail begins at
\(120000\pi/\sqrt{15}\). Equation~\eqref{app:tailresult} is a bound
for the heated function itself, with its full analytic error included.

\section{The marked-quartet contraction theorem}\label{app:motion}

The result below concerns the full heat flow. Dividing out the marked
zeros does not produce another heat solution, so the marked contribution
to every other zero's velocity must remain in the argument.

\begin{theorem}[Marked-quartet contraction]\label{app:markedtheorem}
Let \(f\) be a nonzero real even entire function of finite order less
than two, and let
\[
 H(t_0+\tau,z)=\frac1{\sqrt\pi}\int_{\mathbb R}e^{-v^2}
                      f(z+2\ii\sqrt\tau\,v)\,\dd v
 \qquad(\tau\ge0).
\]
Assume that no function in the time interval under consideration is
identically zero. Let \(B\ge0\), \(S=t_0+B^2/2<T\), and suppose:
\begin{enumerate}
 \item For \(t_0\le t<T\), four distinct simple zeros form the same
 continued quartet \(\pm a(t)\pm\ii b(t)\), where \(a(t),b(t)>0\)
 are continuous, \(a(t)\) has a finite limit at \(T\), and
 \(b(t)\to0\) as \(t\uparrow T\).
 \item Every other zero of \(H(t_0,\cdot)\), counted with multiplicity,
 lies in \(|\im z|\le B\).
 \item For \(t_0\le t\le S\), every unmarked zero lies outside both
 open disks \(|z-a(t)|<b(t)\) and \(|z+a(t)|<b(t)\).
\end{enumerate}
Then every unmarked zero at \(t\in[t_0,S]\) satisfies
\begin{equation}
 |\im z|^2\le\max\{B^2-2(t-t_0),0\}.
 \label{app:heightcontraction}
\end{equation}
Every unmarked zero is real for \(S\le t<T\), and every zero at
\(T\) is real. All zeros remain real at every later time for which
the stated heat family is defined.
\end{theorem}

\subsection{Finite polynomial dynamics and the circle condition}

The following is the standard zero-motion identity underlying collision
arguments \cite{CSV1994,RodgersTao2020}. For a real polynomial heat flow
\(p_t=-p_{zz}\), differentiation at a simple zero gives
\begin{equation}
 z_j'=\frac{p_{zz}(z_j)}{p_z(z_j)}
          =2\sum_{k\ne j}\frac1{z_j-z_k}.
 \label{app:zeroODE}
\end{equation}
Let \(z=x+\ii y\), \(y>0\), be a zero with maximal imaginary part
among the unmarked zeros. Every other unmarked zero \(w=u+\ii v\)
has \(v\le y\) and contributes
\(-2(y-v)/|z-w|^2\le0\) to \(y'\). Its conjugate contributes
exactly \(-1/y\). A marked pair \(a\pm\ii b\) contributes
\begin{align}
 &-2\left\{\frac{y-b}{(x-a)^2+(y-b)^2}
          +\frac{y+b}{(x-a)^2+(y+b)^2}\right\}\notag\\
 &\qquad=-\frac{4y((x-a)^2+y^2-b^2)}
 {((x-a)^2+(y-b)^2)((x-a)^2+(y+b)^2)}.
 \label{app:markedforce}
\end{align}
The sign is nonpositive precisely outside the corresponding open disk.
The reflected pair has the same expression with \(a\) replaced by
\(-a\). Under the two disk exclusions,
\(y'\le-1/y\), or \((y^2)'\le-2\).

For comparison, if \(H=P R\), where
\(P=((z-a)^2+b^2)((z+a)^2+b^2)\), then
\[
 R_t=-R_{zz}-2\frac{P_z}{P}R_z-\frac{P_t+P_{zz}}P R.
\]
The additional drift \(2P_z/P\) at a zero of \(R\) is exactly the
marked contribution in \eqref{app:markedforce}. The proof does not
apply a strip theorem to \(R\) as though this drift vanished.

\subsection{Multiple zeros and finite nonreal-zero counts}

Suppose at time \(u\) that
\(p(u,z)=(z-w)^mG(z)\), \(G(w)\ne0\), and put
\(g=G'(w)/G(w)\). For \(h>0\), the \(m\) nearby zeros have expansions
\begin{equation}
 w_j(u+h)=w+\sqrt h\,\xi_j+2gh+O(h^{3/2}),
 \label{app:Hermitesplitting}
\end{equation}
where \(\xi_j\) are the distinct real zeros of
\(h_m(X)=e^{-\partial_X^2}X^m\). To verify this, set
\(z-w=\sqrt h X\) and divide by \(G(w)h^{m/2}\). The equation becomes
\[
 h_m(X)+\sqrt h\,g h_{m+1}(X)+O(h)=0.
\]
The identities \(h_m'=m h_{m-1}\) and
\(h_{m+1}=Xh_m-2m h_{m-1}\), followed by the implicit function
theorem at each simple Hermite root, give the correction \(2g\).

At a highest unmarked multiple zero with height \(y>0\), the right
imaginary derivative of every outgoing branch is \(2\im g\).
The conjugate cluster has the same multiplicity \(m\) and contributes
\(-m/y\le-1/y\). Every other unmarked contribution remains
nonpositive; the marked pairs are still controlled by
\eqref{app:markedforce}. Hence the upper right Dini derivative of
the maximal squared unmarked height is at most \(-2\) while that
height is positive. A switch of the highest branch preserves the
inequality, since the upper right derivative of a finite maximum is
bounded by the largest corresponding derivative among active branches.
Continuous Dini comparison proves the finite-polynomial version of
\eqref{app:heightcontraction}.

With every zero counted as unmarked, the same argument proves ordinary
strip contraction:
\begin{equation}
 \max_{p(t,z)=0}|\im z|^2\le
 \max\left\{\max_{p(t_0,z)=0}|\im z|^2-2(t-t_0),0\right\}.
 \label{app:ordinarycontraction}
\end{equation}
There is a second useful consequence: the number of nonreal zeros of
\(p(t,\cdot)\), counted with multiplicity, cannot increase with \(t\).
That count can change only at a real multiple zero. At real \(w\), all
coefficients in the scaled equation underlying
\eqref{app:Hermitesplitting} are real, so the simple real Hermite roots
continue to actual real roots for small positive \(h\). Such a
collision cannot emit a nonreal pair in forward time. The polynomial's
leading coefficient is constant, so no zero arrives from infinity in
finite time. Finally the discriminant is a nonzero polynomial in time:
after large-positive-time scaling the polynomial tends to a Hermite
polynomial with simple real roots. Thus collision times on a bounded
interval are finite, which justifies assembling the local statements.

\subsection{Canonical-product approximation of the full flow}

Let \(\rho<2\) be the order of \(f\). Its even canonical product is
\begin{equation}
 f(z)=c_0 z^{2m}\prod_j\left(1-\frac{z^2}{\rho_j^2}\right),
 \label{app:canonical}
\end{equation}
with one representative for each pair \(\{\rho_j,-\rho_j\}\), including
multiplicity. Conjugate factors are grouped together. An entire
zero-free factor of order less than two can only be \(e^{A+Bz}\);
evenness forces \(B=0\). Choose radial truncations containing complete
symmetry orbits and the entire marked quartet, and call them
\(p_N(t_0,z)\). These are real even polynomials whose initial unmarked
zeros are genuine zeros of \(f\).

Fix \(p\) with \(\rho<p<2\). The zero-counting bound
\(n(r)=O(1+r^p)\) gives, uniformly in \(N\),
\begin{equation}
 |p_N(t_0,z)|\le|c_0||z|^{2m}
     \prod_j\left(1+\frac{|z|^2}{|\rho_j|^2}\right)
     \le C e^{C|z|^p}.
 \label{app:productbound}
\end{equation}
For example, integrate \(\log(1+r^2/u^2)\) against the zero-counting
measure; its far tail is integrable because \(p<2\). A harmless
increase of \(C\) covers bounded \(r\) and the zero at the origin.
Evolve every full polynomial by its own heat operator:
\begin{equation}
 p_N(t_0+\tau,z)=e^{-\tau\partial_z^2}p_N(t_0,z)
    =\frac1{\sqrt\pi}\int_{\mathbb R}e^{-v^2}
               p_N(t_0,z+2\ii\sqrt\tau v)\,\dd v.
 \label{app:polynomialheat}
\end{equation}
On compact \((\tau,z)\)-sets, \eqref{app:productbound} supplies an
integrable bound of the form \(C\exp(-v^2+C'|v|^p)\).
Uniform tail control and local uniform convergence of the canonical
products yield
\begin{equation}
 p_N(t,z)\longrightarrow H(t,z).\label{app:heatlimit}
\end{equation}
The convergence is locally uniform in \(z\) and uniform on bounded
forward time intervals.
The same estimate shows that each evolved entire function retains order
less than two. The approximants are full canonical products formed at
one initial time and then evolved. They are neither quotients with a
quartet removed nor products reassembled from the zeros at later times.

Passing \eqref{app:ordinarycontraction} through
\eqref{app:heatlimit} by Rouch\'e's theorem proves ordinary strip
contraction for this entire flow. This provides the version used in
\eqref{app:outerstrip} without any positivity assumption on the kernel.

\subsection{Tracking the quartet and passing nonstrict disk bounds}

Work on the compact interval \(I=[t_0,S]\), where the true marked
zeros remain simple, distinct and nonreal. Compactness and the argument
principle give uniform small disks around them, each containing exactly
one zero. Their boundaries have a positive uniform modulus bound.
Equation~\eqref{app:heatlimit} gives the same counts for large \(N\).
Reality and evenness then identify four simple continued paths
\(\pm a_N(t)\pm\ii b_N(t)\), converging uniformly to the marked
quartet. There is \(\delta_0>0\), independent of sufficiently large
\(N\) and \(t\in I\), separating every unmarked polynomial zero
from each marked polynomial zero.

The hypothesis permits zeros on a moving circle. Nevertheless there
exist \(\eta_N\downarrow0\) such that every unmarked polynomial zero
\(z=x+\ii y\) satisfies, uniformly on \(I\),
\begin{equation}
 (x-a_N(t))^2+y^2-b_N(t)^2\ge-\eta_N,
 \qquad
 (x+a_N(t))^2+y^2-b_N(t)^2\ge-\eta_N.
 \label{app:approxdisks}
\end{equation}
To prove this, first exclude the exterior of a fixed large disk, where
both left sides are positive because \(a_N,b_N\) are uniformly bounded.
If a uniformly negative violation remained in that disk, choose
subsequences \(t_N\to t\) and \(z_N\to z\). Local uniform convergence
would give \(H(t,z)=0\). The uniform separation from the marked zeros
would make it unmarked, and the negative limiting inequality would
contradict the stated disk exclusion. Taking the supremum of the
negative violations proves \eqref{app:approxdisks} with an error tending
to zero; a decreasing majorant may be chosen if desired.

Define
\[
 q_N(t)=\max\bigl(\{0\}\cup
       \{(\im z)^2:z\text{ is an unmarked zero of }p_N(t,\cdot)\}\bigr).
\]
Thus \(q_N=0\) when there are no unmarked zeros.
Put \(D_0=\max\{B,b(t_0)\}\). All initial polynomial zeros have
imaginary height at most \(D_0\), and
\eqref{app:ordinarycontraction} bounds later heights by the same value.
At a highest unmarked upper zero, each marked-pair contribution in
\eqref{app:markedforce} is at most
\(4y\eta_N/\delta_0^4\). Thus the upper right Dini derivative of the
maximal squared unmarked height \(q_N\) satisfies, while \(q_N>0\),
\[
 D^+q_N\le-2+\epsilon_N,\qquad
 \epsilon_N=\frac{16D_0^2\eta_N}{\delta_0^4}\longrightarrow0.
\]
The multiple-zero argument remains valid, since all external
interactions have the same bounds. For sufficiently large \(N\),
continuous Dini comparison yields
\begin{equation}
 q_N(t)\le\max\{B^2-(2-\epsilon_N)(t-t_0),0\}.
 \label{app:approxheight}
\end{equation}
The zero level cannot initiate a positive excursion subject to this
negative upper derivative. Equivalently, at that level the polynomial
has only the four marked nonreal zeros, and the nonreal-zero count
cannot increase while those four remain nonreal.

If any unmarked zero of \(H(t,\cdot)\) violated
\eqref{app:heightcontraction}, a small disk about it could be chosen
away from both the marked quartet and the proposed strip. Rouch\'e's
theorem and \eqref{app:heatlimit} would put a polynomial zero in that
disk for all large \(N\), contradicting \eqref{app:approxheight}.
This proves the height assertion. In particular the proof requires
neither a highest zero of the entire function nor differentiation of
an infinite supremum.

\subsection{After the remainder has reached the real axis}

At \(S\), the only nonreal zeros are the four marked simple zeros.
Form new symmetric canonical-product truncations of \(H(S,\cdot)\),
retaining those four zeros and truncating the other, now real, zeros.
Each polynomial has exactly four nonreal zeros. Evolve these full
polynomials from \(S\). Their nonreal-zero counts cannot increase, and
their flows converge locally uniformly to \(H\) on bounded future
time intervals, by the heat semigroup and
\eqref{app:productbound}--\eqref{app:heatlimit}.

If \(H(t,\cdot)\) had more than four nonreal zeros, finitely many small
disjoint disks away from the real axis would detect that many, counted
with multiplicity. Rouch\'e's theorem would give the same contradiction
for large polynomial approximants. Hence there are at most four
nonreal zeros for every \(t\ge S\). For \(S\le t<T\), the continued
marked quartet supplies all four, so every other zero is real; disk
exclusion is no longer needed.

At \(T\), a nonreal zero would persist by Rouch\'e's theorem in a
small disk away from the real axis at times immediately below \(T\).
The only nonreal zeros then are the marked quartet, whose imaginary
parts tend to zero, which is impossible. Every zero at \(T\) is
therefore real. New real-rooted canonical-product truncations at \(T\)
and the same argument establish preservation for all later times.
This proves Theorem~\ref{app:markedtheorem}.

In the present application the certified values are
\[
 t_0=\frac{219}{800},\qquad B=\frac14,\qquad
 S=t_0+\frac{B^2}{2}=\frac{61}{200}<t_*.
\]
The global quarter strip supplies the initial condition; the compact
all-time disk counts supply the geometric condition. The theorem then
identifies the certified landing time as the endpoint of the all-real half-line.

\section{Certified contours and numerical evaluation}
\label{comp:appendix}

This appendix supplies the analytic estimates and numerical error analysis
used by the finite certificates. Its inequalities concern the exact function
\(H_t\), not a sampled surrogate. Finite arithmetic checks then establish
strict inequalities with the recorded margins. Throughout, \(c=2\pi/\sqrt{15}\),
\(t_0=219/800\), and \(r(k)\) is the representation number in the theta
kernel. Decimal constants used as bounds denote exact decimal rationals.
The conventions for interval endpoints and the floating-point assumptions
are specified in Section~\ref{comp:reproducibility}.

\subsection{Elementary kernel and derivative bounds}
\label{comp:low-evaluation}

Completing the square gives
\[
 q(m,n)=(m+n/2)^2+15n^2/4,
 \qquad
 r(k)\le8\sqrt{k/15}+2\le6k.
\]
The finite enumeration of \(r(k)\), \(1\le k\le128\), is complete in
\(|n|\le20\), \(|m|\le30\): the sharper necessary bounds are
\(|n|<6\) and \(|m|<15\). For \(w=x\pm i/4\), \(x\ge0\),
use \(8/5<c<2\) and \(\cos(1/2)\ge7/8\). A term of the kernel is
bounded by \(96k^3e^{5x-ke^{2x}}\). Since \(e^{-1}<3/8\),
\[
 \sum_{k\ge1}k^3e^{-ke^{2x}}
 \le e^{-e^{2x}}\sum_{k\ge1}k^3(3/8)^{k-1}
 =\frac{10816}{625}e^{-e^{2x}}.
\]
Consequently, on the real axis and on these two horizontal lines,
\begin{equation}
 |\Phi(x\pm i/4)|\le2000e^{5|x|-e^{2|x|}}.
 \label{comp:kernel-majorant}
\end{equation}
Evenness and conjugation give the assertion for negative \(x\).

For a derivative order \(k\), the low-height evaluator uses the half-line
trapezoidal rule of step \(h_0=1/128\), retaining \(u=jh_0\),
\(0\le j\le512\), and the coefficients \(r(k)\) through 128. The node
at zero has half weight and every positive node, including 4, has full
weight. Thus this is a truncation of an infinite trapezoidal rule.
The differentiated integrand is
\[
 f_k(u)=u^ke^{tu^2}\Phi(u)\cos(zu+k\pi/2).
\]
For \(|\Re z|\le X\), \(|\Im z|\le Y\), \(0\le t\le1\), its full-line
boundary \(L^1\) norm is at most
\begin{equation}
 4000e^{X/4}\int_0^\infty
 (x+1)^k e^{x^2+(5+Y)x-e^{2x}}\,dx.
 \label{comp:low-L1}
\end{equation}
On \([0,4]\) this integral is bounded by
\(4\cdot5^ke^{16+4(5+Y)}\). On \([4,\infty)\), each of
\(x^2+(5+Y)x\) and \(k\log(x+1)\) is at most \(e^{2x}/4\)
for the rows below; checking at 4 and differentiating proves persistence.
The remaining integral is less than 1. This proves the boundary bounds
in Table~\ref{comp:derivative-table}.

\begin{table}[htbp]
\centering
\caption{Uniform derivative domains and assigned componentwise errors.
The last column includes all analytic truncations; arithmetic rounding is
enclosed separately by directed intervals.}
\label{comp:derivative-table}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Use & \(k\le\) & \(X\) & \(Y\) & Assigned error\\
\midrule
Local double zero & 6 & 31 & 0 & \(10^{-55}\)\\
Low rectangle & 20 & 40.1 & 1.301 & \(10^{-42}\)\\
Uniform circle counts & 36 & 32 & 1 & \(10^{-29}\)\\
\bottomrule
\end{tabular}
\end{table}

The respective boundary bounds are \(10^{29},10^{42},10^{55}\).
For example, the middle bound follows from
\[
 4000e^{10.025}\bigl(4\cdot5^{20}e^{41.204}+1\bigr)
 <2.704\times10^{40}<10^{42}.
\]
If \(B\) is the chosen boundary bound, shifting each nonzero Fourier
alias to \(\Im u=\pm1/4\) and summing the geometric series gives the
conservative discretisation error
\begin{equation}
 E_{\rm disc}=\frac{4B}{e^{64\pi}-1}.
 \label{comp:low-alias}
\end{equation}
Analyticity and the double exponential decay justify Poisson summation;
this is the standard strip-contour mechanism for exponentially convergent
trapezoidal rules \cite{TrefethenWeideman2014}.

The omitted coefficient tail, at a retained real node, satisfies
\[
 96\sum_{k\ge129}k^3e^{5u-(8/5)ke^{2u}}
 \le96\frac43\,129^3e^{-(8/5)129}.
\]
Indeed the exponent decreases with \(u\ge0\), and the ratio of consecutive
terms at zero is at most \((130/129)^3e^{-8/5}<1/4\).
For the three rows of Table~\ref{comp:derivative-table}, valid total
coefficient-truncation bounds are respectively
\begin{align}
 E_{\theta,6}&=5\cdot4^6e^{16}\,96\frac43\,129^3e^{-(8/5)129},\notag\\
 E_{\theta,20}&=5\cdot4^{20}e^{21.2}\,96\frac43\,129^3e^{-(8/5)129},\notag\\
 E_{\theta,36}&=5\cdot4^{36}e^{20}\,96\frac43\,129^3e^{-(8/5)129}.
 \label{comp:low-theta-tail}
\end{align}
For the middle row, the exact retained weights sum to \(1025/256\), and
\((1025/256)e^{0.004}<5\); this pays for the allowed height 1.301.
For \(u\ge4\), all three omitted derivative integrands are at most
\(e^{-e^{2u}/4}\). This follows by comparing
\(8+u^2+(k+5+Y)u\) with \(3e^{2u}/4\).
At successive nodes the envelope decreases by a factor less than
\(e^{-e^8/256}<1/2\); its omitted weighted sum is less than
\(10^{-300}\). Directed scalar checks give
\(E_{\rm disc}+E_{\theta,k}+10^{-300}\) smaller than the assigned
error in each row. These are absolute bounds and remain valid at zeros.

\subsection{The local double zero and the low rectangle}
\label{comp:local-certificates}
\label{comp:collision}
\label{comp:local}

For \(F(x,t)=(H_t(x),H_t'(x))\), the Jacobian is
\begin{equation}
 J(x,t)=\begin{pmatrix}H_t'(x)&-H_t''(x)\\
                        H_t''(x)&-H_t'''(x)\end{pmatrix}.
 \label{comp:collision-jacobian}
\end{equation}
A short certificate sufficient for the theorem uses the exact rational centre
\begin{align*}
 x_0&=30.4346708620752215884579770610896330076141,\\
 t_c&=0.3052707130243073402593374142166894993692,
\end{align*}
the box \(\Delta=[-10^{-30},10^{-30}]^2\), and the integer matrix
\begin{equation}
 Y=\begin{pmatrix}55682824&20813863\\-20813863&0\end{pmatrix}.
 \label{comp:integer-preconditioner}
\end{equation}
Put \(p_0=(x_0,t_c)\). Evaluate the derivatives by the first row of
Table~\ref{comp:derivative-table}, at 85 decimal digits with directed
intervals. With \(J\) given by \eqref{comp:collision-jacobian}, the
computed enclosures satisfy
\begin{align}
 |(I-YJ(p_0+\Delta))_{ij}|&<10^{-6}\quad(1\le i,j\le2),\notag\\
 K:=-YF(p_0)+(I-YJ(p_0+\Delta))\Delta
     &\subset(-10^{-36},10^{-36})^2,\label{comp:collision-test}\\
 4.8\times10^{-8}<H_t''(x)&<4.9\times10^{-8}
                 \quad((x,t)\in p_0+\Delta).\notag
\end{align}
For reference, the component maxima of the computed Krawczyk image are
less than \(7.303\times10^{-38}\) and \(1.525\times10^{-38}\).
Every input in this test, apart from the explicitly enclosed elementary
functions in the theta evaluator, is an integer or an exact decimal
rational. The matrix need not be an exact inverse; it is deliberately
chosen with integer entries.

The map \(p\mapsto p-YF(p)\) maps the box strictly into itself, by
\eqref{comp:collision-test}, and has maximum-norm contraction constant
less than \(2\times10^{-6}\). Its unique fixed point satisfies \(F=0\),
since \(\det Y=20813863^2\ne0\). Conversely every zero of \(F\) in
the box is a fixed point, proving uniqueness. A fixed point belongs to
\(p_0+K\), so the \(10^{-36}\) displacement bound proves directly the
short rational collision box stated in the theorem. The positive second
derivative proves nondegeneracy. At the solution the determinant of
\eqref{comp:collision-jacobian} is \((H_{t_*}''(x_*))^2>0\), and the
heat equation gives the local fold expansion used in the main text.

This simplified certificate was recomputed during manuscript preparation.
It uses the same analytically validated theta evaluator as the original
interval certificate, but replaces its long decimal preconditioner by
\eqref{comp:integer-preconditioner}. Its root is inside the original
uniqueness box, so it identifies the same marked collision. Separate
384- and 512-bit integer-ball calculations reproduce that collision;
the latter gives an a posteriori displacement less than
\(5\times10^{-101}\) from its recorded centre. Those finer enclosures
are supplementary and are not needed for the theorem's thirty-decimal
endpoints. Every displayed endpoint used in the theorem is an outward
rational bound, not a truncated floating-point display.

For the low rectangle
\(\mathcal L=[-1/10,40]+i[1/4,13/10]\), every vertex, midpoint and
subdivision length is an exact rational. Each segment has half-length at
most \(1/8\). For its midpoint \(z_c\) and half-length \(r\), the image
lies in a disk of radius
\begin{equation}
 V_{\mathcal L}=\sum_{j=1}^{20}
       \frac{|H_{t_0}^{(j)}(z_c)|r^j}{j!}
       +\frac{2\times10^{17}r^{21}}{21!}
 \label{comp:low-image-disk}
\end{equation}
about \(H_{t_0}(z_c)\). The derivative enclosures are those of the middle
row above. To prove the remainder, throughout each Taylor disk
\(|\Im z|<1.426\), and
\[
 |H_t^{(21)}(z)|\le2000\int_0^\infty
 u^{21}e^{u^2+6.426u-e^{2u}}\,du
 \le4000\cdot2^{21}e^{16.852}+1<2\times10^{17}.
\]
The head estimate uses \(0\le u\le2\). For \(u\ge2\),
\(8+21\log u+2u^2+6.426u<e^{2u}\), so the remaining integrand is at
most \(e^{-u^2}\); the inequality follows at 2 and persists by its first
and second derivatives.

An adaptive bisection accepts a segment only when a directed upper bound
for \(V_{\mathcal L}\) is smaller than a directed lower bound for
\(|H_{t_0}(z_c)|\). There are 338 accepted segments, maximum subdivision
depth 6, and maximum radius ratio less than 0.895926. The exact image arc
and the chord joining its exact endpoint images lie in the same convex
zero-free disk. Hence they are homotopic there, with endpoints fixed.
Endpoint imaginary signs and the real coordinate
\[
 \frac{\Re a\,\Im b-\Re b\,\Im a}{\Im b-\Im a}
\]
of every sign-changing chord's real-axis crossing are certified by
interval arithmetic. Counting crossings of the positive ray gives winding
one. The argument principle therefore counts exactly one zero in
\(\mathcal L\), including multiplicity.

A Rouch\'e disk of radius \(10^{-6}\), about the exact decimal centre
\begin{align*}
 z_0={}&30.491046699805923580640143159181397289158018537289896096811323089\\
 &+0.25329077278629736753901492492274070262358345340139347396362726588\,i,
\end{align*}
satisfies, with \(r_0=10^{-6}\),
\[
 |H_{t_0}(z_0)|+\sum_{j=2}^{20}
       \frac{|H_{t_0}^{(j)}(z_0)|r_0^j}{j!}
       +\frac{2\times10^{17}r_0^{21}}{21!}
 <2.559\times10^{-20}
 <1.146\times10^{-14}<r_0|H_{t_0}'(z_0)|.
\]
Rouch\'e's theorem compares \(H_{t_0}\) with
\(H_{t_0}'(z_0)(z-z_0)\) on the circle. It contains
exactly one zero, lies strictly above \(\Im z=1/4\), and is contained
in the marked inner disk. Thus the sole zero counted in \(\mathcal L\)
is the marked upper zero.

\subsection{Uniform circle counts on real time intervals}
\label{comp:circles}
\label{comp:disks}

The outer circle is \(|z-61/2|=3/4\), for
\(1/4\le t\le T_+=0.30527071302431\). It uses 32 arcs and 15 time
slabs. The inner circle is \(|z-61/2|=1/2\), for
\(t_0\le t\le S=61/200\), and uses 20 arcs and eight slabs. The time
slabs have half-width \(h_t\le1/512\). An arc of radius \(R\), in a
division into \(n\) equal arcs, is contained in the disk of radius
\(r=2R\sin(\pi/(2n))<0.08\) about its exact angular midpoint.
The endpoint angles are \(2\pi(j+1/3)/n\); the offset avoids
symmetry-forced real endpoint images.

For \(|\Im z|\le13/10\), the moment bounds needed below are
\begin{equation}
 |H_t^{(18)}(z)|<B_0,
 \qquad |H_t^{(21+2k)}(z)|<4^k B_0\quad(0\le k\le8),
 \qquad B_0=2\times10^{17}.
 \label{comp:moment-hierarchy}
\end{equation}
To verify them, split the majorant
\(2000\int_0^\infty u^ne^{u^2+6.3u-e^{2u}}du\) at 2.
The head is at most \(4000\cdot2^ne^{16.6}\), and
\(4000\cdot2^{21}e^{16.6}+1<B_0\).
For the tail, use
\(8+37\log u+2u^2+6.3u<e^{2u}\), \(u\ge2\).
At 2 the left side is less than 54.5, while
\(\sum_{j=0}^{11}4^j/j!>54.5\); derivative comparison propagates the
inequality. The remaining integral is less than 1.

Expand first in time about a slab centre \(t_c\), using
\(\partial_t^kH=(-1)^kH^{(2k)}\), through degree 8, and then in space
about an arc midpoint \(z_c\), through degree 20. For every point of
the entire arc and every time in the entire slab, the variation from
\(H_{t_c}(z_c)\) is at most
\begin{align}
 V_{\rm st}={}&
 \sum_{\substack{0\le j\le20,\ 0\le k\le8\\(j,k)\ne(0,0)}}
 \frac{|H_{t_c}^{(j+2k)}(z_c)|r^jh_t^k}{j!k!}\notag\\
 &+B_0\frac{h_t^9}{9!}
  +B_0 e^{4h_t}\frac{r^{21}}{21!}.
 \label{comp:space-time-radius}
\end{align}
The first remainder uses order 18, and the second follows by summing
the hierarchy \eqref{comp:moment-hierarchy}. The largest evaluated
derivative is 36 and the largest remainder derivative is 37.
All lie in the stated domains of the uniform estimates.

The strict directed test \(V_{\rm st}<|H_{t_c}(z_c)|\) passes in all
480 outer and 160 inner arc--time boxes. At the respective starting
times the same convex-disk homotopy and interval ray crossings as above
give winding two. Uniform boundary nonvanishing keeps that count constant
on each whole time interval. Evenness supplies the negative-centred disks.
These are continuous-time certificates; no inference from a time sample
is needed. A nonreal multiple zero in one fixed disk would, with its
conjugate, already contribute at least four zeros, contradicting its
count of two. At a real multiple zero, the local Hermite expansion from
Appendix~\ref{app:motion} applies also to this analytic entire heat family
and gives real branches in forward time. Since no zero crosses the
fixed boundary, an earlier real landing could not be followed by the
nonreal pair certified immediately before $t_*$. The same simple
conjugate pair therefore continues to the certified fold.
The fixed outer disk then identifies the local fold's pair,
and the inner disk gives
\[
 |a(t)-61/2|+b(t)<\sqrt2/2<3/4\qquad(t_0\le t\le S).
\]
This is the geometric input for the marked-quartet theorem.

\section{Shifted theta quadrature at high frequencies}
\label{comp:quadrature}

Set
\[
 \phi=\frac\pi4-\frac1{5000},\quad h=2^{-16},\quad
 U=6,\quad J=393216,\quad d=\frac3{20000}.
\]
Let \(K_\phi(u)=e^{t_0(u+i\phi)^2}\Phi(u+i\phi)\). Analyticity and
double exponential decay justify moving the full integration line, giving
\begin{equation}
 g(z):=e^{\phi z}H_{t_0}(z)
  =\frac12\int_{\mathbb R}K_\phi(u)e^{izu}\,du,
 \qquad
 G(z)=\frac h2\sum_{j=-J}^{J}K_\phi(jh)e^{izjh}.
 \label{comp:shifted-sum}
\end{equation}

\begin{lemma}[Uniform shifted quadrature]
\label{comp:quadrature-lemma}
For \(|\Re z|\le100000\), \(|\Im z|\le3/2\),
\( |g(z)-G(z)|<1/1000\).
\end{lemma}

\begin{proof}
The sharper pointwise representation bound
\(r(k)\le(9/2)k\) follows from
\(r(k)\le8\sqrt{k/15}+2\) and \(\sqrt{15}>16/5\).
The cumulative count satisfies, for \(v\ge1\),
\[
 \sum_{k\le v}r(k)
 \le(2\sqrt v+1)(4\sqrt{v/15}+1)-1
 \le(2+12/\sqrt{15})v<6v.
\]
Stieltjes integration by parts therefore bounds
\(\sum_{k>K}r(k)/k^2\le12/K\). Exact enumeration through 2000 gives
\begin{equation}
 R_2:=\sum_{k\ge1}\frac{r(k)}{k^2}
 \le\sum_{k\le2000}\frac{r(k)}{k^2}+\frac{12}{2000}
 <2.689807160568422<\frac{27}{10}.
 \label{comp:R2}
\end{equation}
The enumeration box \(|n|\le30\), \(|m|\le80\) is complete, because
\(q\le2000\) forces \(|n|<24\), \(|m+n/2|<45\), and \(|m|<57\).

For \(b\in[\phi-d,\phi+d]\),
\[
 c\cos(2b)\ge c\sin(1/10000)>
 \beta:=\frac{81}{500000}.
\]
The rational bounds \(1256/775<c<13/8\), together with
\(\sin v\ge v-v^3/6\), prove this strictly. For \(u\ge0\), put
\[
 \Phi_b^+(u)=\sum_{k\ge1}r(k)\,2ck e^{3u}
                    (ck e^{2u}+2)e^{-\beta k e^{2u}}.
\]
For \(|y|\le Y=3/2\), conjugation and evenness imply
\begin{equation}
 \int_{\mathbb R}|e^{t_0(u+ib)^2}\Phi(u+ib)|e^{-yu}\,du
 \le2\int_0^\infty e^{t_0u^2+Yu}\Phi_b^+(u)\,du.
 \label{comp:shifted-L1-start}
\end{equation}
Split at \(V=11/2\). On the head, \(t_0u^2\le t_0Vu\), and
\(A=Y+t_0V=3.005625\). Define \(\delta=9/3200\), so
\((1+A)/2=2+\delta\). Substitution \(v=\beta k e^{2u}\), extending
the resulting positive integrals to \((0,\infty)\), and
\eqref{comp:R2} give the head bound
\begin{equation}
 B_{\rm head}\le\frac{27}{10}
 \left(c^2\beta^{-4-\delta}\Gamma(4+\delta)
          +2c\beta^{-3-\delta}\Gamma(3+\delta)\right)
 <6.471866383561016\times10^{16}.
 \label{comp:shifted-head}
\end{equation}
Here log-convexity gives
\(\Gamma(4+\delta)\le6\cdot4^\delta<6.1\) and
\(\Gamma(3+\delta)\le2\cdot3^\delta<2.01\).

On the tail, \(q=e^{-\beta e^{2u}}<10^{-4}\). The power-sum identities
\[
 \sum_{k\ge1}k^3q^k=\frac{q(1+4q+q^2)}{(1-q)^4},\qquad
 \sum_{k\ge1}k^2q^k=\frac{q(1+q)}{(1-q)^3}
\]
yield
\[
 e^{t_0u^2+Yu}\Phi_b^+(u)
 \le P_\beta(u):=9\frac{13}{8}
 e^{t_0u^2+(Y+3)u}
 \left(1.001\frac{13}{8}e^{2u}+2.002\right)e^{-\beta e^{2u}}.
\]
Its logarithmic derivative is at most
\(2t_0u+Y+5-2\beta e^{2u}\), which is less than \(-9\) at \(V\)
and decreases thereafter. Therefore its integral is at most
\(P_\beta(V)/9\), and
\(P_\beta(V)<1.933294068331064\times10^{16}\).
Thus the full-line norm in \eqref{comp:shifted-L1-start} is uniformly
less than
\begin{equation}
 2(B_{\rm head}+P_\beta(V)/9)
 <1.337335367119561\times10^{17}<M:=1.5\times10^{17}.
 \label{comp:shifted-M}
\end{equation}

Poisson summation applies to \(K_\phi(u)e^{-yu}\). Moving a nonzero
Fourier alias to height \(+d\) or \(-d\) according to its frequency
sign bounds it by \(M e^{-d|x-2\pi k/h|}\), where \(x=\Re z\).
The phase caused by \(e^{-yu}\) has modulus one. Since
\(|x|\le100000<2\pi/h\), the factor \(1/2\) in
\eqref{comp:shifted-sum} gives
\begin{align}
 \left|g(z)-\frac h2\sum_{j\in\mathbb Z}
                         K_\phi(jh)e^{izjh}\right|
 &\le\frac{M\cosh(dx)}{e^{2\pi d/h}-1}\notag\\
 &\le\frac{Me^{100000d}}{e^{2\pi d/h}-1}
 <0.000734138281.
 \label{comp:alias-bound}
\end{align}

For the omitted nodes, use the larger damping on the actual sampling
line, not the weaker analytic-boundary damping:
\[
 c\cos(2\phi)=c\sin(1/2500)>
 \beta_0:=\frac{81}{125000}.
\]
The same envelope with \(\beta_0\) satisfies
\(P_{\beta_0}(6)<6.179174358857988\times10^{-24}\), and its
logarithmic derivative is less than \(-200\) for all \(u\ge6\).
Consequently
\begin{equation}
 \frac h2\sum_{|j|>J}|K_\phi(jh)e^{izjh}|
 \le\frac{hP_{\beta_0}(6)}{e^{200h}-1}<3.1\times10^{-26}.
 \label{comp:omitted-nodes}
\end{equation}
Combining \eqref{comp:alias-bound} and \eqref{comp:omitted-nodes}
proves the lemma. All constants above are rational comparisons or
directed evaluations of the displayed scalar expressions; none comes
from samples of the kernel.
\end{proof}

\subsection{Directed evaluation of every retained kernel node}
\label{comp:modular-kernel}

For \(v=e^{2w}\), \(\tau=i(2/\sqrt{15})v\), parity separation in
\(q(m,n)=(m+n/2)^2+15n^2/4\) gives
\begin{equation}
 \Theta(v)=\theta_3(\tau)\theta_3(15\tau)
                         +\theta_2(\tau)\theta_2(15\tau).
 \label{comp:theta-factorisation}
\end{equation}
With derivatives taken in \(w\), the exact pole-cleared kernel is
\begin{equation}
 \Phi(w)=e^w\left(\frac{d}{dw}\Theta(e^{2w})
                   +\frac12\frac{d^2}{dw^2}\Theta(e^{2w})\right).
 \label{comp:theta-jet}
\end{equation}
The evaluator propagates the three Taylor coefficients through degree two;
the initial jet of \(\tau\) is \((\tau,2\tau,2\tau)\).
The identities \eqref{comp:theta-factorisation}--\eqref{comp:theta-jet}
show that the sampled kernel already includes the factor \(s(s-1)\)
in the completion.

For an integer translation \(n\), writing \(q=\tau-n\), use
\(\theta_2(\tau)=e^{i\pi n/4}\theta_2(q)\); \(\theta_3\) and
\(\theta_4\) are unchanged when \(n\) is even and interchanged when
\(n\) is odd. Under inversion,
\[
 (\theta_2,\theta_3,\theta_4)(q)
 =(-iq)^{-1/2}(\theta_4,\theta_3,\theta_2)(-1/q),
\]
with the square root determined in the right half-plane. These exact
identities hold for every chosen integer \(n\); the numerical choice
of a convenient translation introduces no approximation to the identity.
All subsequent operations and jet compositions use directed rectangular
complex intervals.

The base series is used only where \(\Im\tau\ge4/5\), a weaker
inequality than the program's threshold. Terms \(1\le k\le12\)
are retained for \(\theta_3,\theta_4\), and \(0\le k\le12\)
for \(\theta_2\). For each Taylor coefficient with respect to the reduced
variable \(\tau\), of order zero, one or two, the omitted absolute terms are bounded by
\(32k^4e^{-(12/5)k^2}\), \(k\ge13\). Their ratio is at most
\((14/13)^4e^{-(12/5)27}<1/2\), hence their sum is less than
\begin{equation}
 64\cdot13^4e^{-(12/5)13^2}<10^{-169}.
 \label{comp:theta-base-tail}
\end{equation}
The \(\theta_2\) tail starts at the larger half-integer 13.5.
Padding every real and imaginary coefficient interval by \(10^{-120}\)
therefore encloses all omitted terms. This is done before jet composition,
so derivative amplification is also enclosed.

The program uses 128-bit MPFR endpoints \cite{MPFR2007}, directed in every elementary
operation, and outputs outward binary64 endpoints for each of 393217
nonnegative nodes. The four columns are real lower, real upper, imaginary
lower and imaginary upper. Evenness and reality give
\(K_\phi(-u)=\overline{K_\phi(u)}\) and \(K_\phi(0)\in\mathbb R\).
These supply the negative nodes without further evaluation.

\section{A validated transform and continuous winding count}
\label{comp:fft}

The bridge rectangle is
\[
 \mathcal R=[1629\pi/128,4000000\pi/128]+i[1/4,5/4].
\]
The computation uses the exact finite sum \(G\) of
\eqref{comp:shifted-sum}, together with the proved uniform quadrature
bound. It reserves the deliberately larger quadrature allowance
\(q_0=10\); the proof only needs that this covers the bound in
Lemma~\ref{comp:quadrature-lemma}.

\subsection{Transform convention and input intervals}
\label{comp:dft}

For a fixed \(y\), place the coefficients
\((h/2)K_\phi(jh)e^{-yjh}\) at index \(j\), and the negative-index
coefficients \((h/2)\overline{K_\phi(jh)}e^{yjh}\) at index \(N-j\),
where \(N=2^{24}\). The zero coefficient occurs once. The unnormalised
positive-sign DFT evaluates \(G\) at
\(x_k=2\pi k/(Nh)=k\pi/128\). Its butterflies are
\((a,b)\mapsto(a+b,(a-b)\omega)\), and the final bit-reversal permutation
restores the indicated sample order. No extra factor \(N^{-1}\) is used.

Each interval kernel node is replaced by a chosen binary64 midpoint and
an explicitly enlarged componentwise radius. At zero the imaginary
midpoint is set to zero only after verifying that its interval contains
zero, and the radius is recomputed. Let \(m_j\) be the sum of the two
componentwise absolute endpoint bounds, and \(r_j\) the sum of component
radii. For a given \(y\), an outward majorant for the exact and midpoint
coefficient \(\ell^1\) norms is
\begin{equation}
 L(y)=(1+10^{-8})\frac h2
            \sum_{j=0}^{J}m_j(e^{yjh}+e^{-yjh}).
 \label{comp:L1-input}
\end{equation}
Counting the zero term twice is harmless. The same weighted sum of
\(r_j\), with the additional allowances below, bounds input uncertainty.

\subsection{Forward bounds for floating-point operations}
\label{comp:rounding}

Put \(u=2^{-53}\), the binary64 unit roundoff. The following bounds
use the standard forward-error model \cite{Higham2002}; the complete
constants for this transform are derived here. For finite normal
operands, componentwise rounded complex addition has normwise error at
most \(u(|a|+|b|)\); the usual complex multiplication has error at
most \(4u|a||b|\). The latter bound follows directly from the four
real products and two sums, and is deliberately larger than the
\(\sqrt2(2u+u^2)\) bound.

There are only 23 primitive roots
\(e^{2\pi i2^b/N}\), \(0\le b\le22\). They are enclosed with
65-decimal directed intervals, and every actual conversion to a binary64
component midpoint is checked against its interval. Its complex absolute
error is less than \(2u\). Each twiddle is a product of at most 23
primitive roots, so its error from the exact unit root is at most
\begin{equation}
 [(1+2u)(1+4u)]^{23}-1<1.532108\times10^{-14}<\varepsilon:=2^{-44}.
 \label{comp:twiddle-error}
\end{equation}
Exact sign changes supply the other half of the circle.
Similarly, each positive exponential grid entry is obtained from at most
19 primitive positive exponentials and 19 scalar products. Primitive
conversions for every required rate \(j/32\), \(-48\le j\le48\),
are checked with directed intervals. Thus its relative error is at most
\begin{equation}
 [(1+2u)(1+u)]^{19}-1<6.328272\times10^{-15}<\varepsilon.
 \label{comp:exp-error}
\end{equation}

At one butterfly the second output's local error is bounded by
\(\kappa(|a|+|b|)\), where
\(\kappa=(1+\varepsilon)(1+u)(1+4u)-1<2^{-43}\).
The first output has a smaller bound. Induction over all 24 stages gives
the per-output forward bound
\begin{equation}
 E_{\rm FFT}\le[(1+2^{-43})^{24}-1]L(y)
                    <25\cdot2^{-43}L(y).
 \label{comp:fft-forward}
\end{equation}
Indeed if the preceding error envelope is \(rL\), the next is at most
\(((1+\kappa)(1+r)-1)L\). This argument makes no assumption about
cancellation or about the relative size of a particular transform value.

The positive-sum inflation in \eqref{comp:L1-input} pays for the actual
reductions even if they are performed sequentially:
\(\gamma_{4(J+1)}=4(J+1)u/(1-4(J+1)u)<2\times10^{-10}<10^{-8}\).
The input uncertainty used in the computation is
\[
 E_{\rm in}=(1+10^{-8})\frac h2
       \sum_{j=0}^{J}r_j(e^{yjh}+e^{-yjh})
       +(2^{-44}+2^{-49})L(y).
\]
The \(2^{-49}\) term covers the scalar operations forming each
coefficient. The horizontal sample error assigned to the exact \(g\) is
\begin{equation}
 E=(1+10^{-8})E_{\rm in}+25\cdot2^{-43}L(y)+q_0.
 \label{comp:sample-error}
\end{equation}
The strict slack in \eqref{comp:twiddle-error} and
\eqref{comp:exp-error} covers the scalar evaluation of these allowances.
All \(L\) values are below \(3\times10^{13}\), so no overflow occurs.
Subnormal absolute errors, even accumulated over all operations, are less
than \(10^{-300}\), far below the displayed strict margins.

On a vertical side the node phase is computed by an exact integer product
\(jk\), reduction modulo \(2^{24}\), and the same twiddle table; its
largest unreduced product is less than \(2^{41}\). Explicit pairwise
summation has at most 19 additions on any path. A conservative bound for
the phase, exponentials, products and sum is
\begin{equation}
 [(1+2^{-44})^2(1+4u)^2(1+u)^{22}-1]L
 <1.170176\times10^{-13}L<2^{-40}L.
 \label{comp:side-error}
\end{equation}
The input-radius sum and \(q_0\) are added. To close the polygon exactly,
each side's two corner values are replaced by the corresponding horizontal
FFT values. The larger observed replacement norm, enlarged by
\(1+10^{-12}\), is added to the entire side's error. The triangle
inequality then covers the replacement without any independence assumption.

\subsection{Exact interpolation constants}
\label{comp:interpolation}

For a segment between samples \(v_0,v_1\), use the 14 nodes
\(-6,-5,\ldots,7\) and their degree-13 Lagrange polynomials
\(L_j(\theta)\), \(0\le\theta\le1\). Let
\(D_j=v_j-2v_{j+1}+v_{j+2}\), \(-6\le j\le5\).
Reconstructing an arbitrary node sequence from its affine part and
second differences proves the polynomial identity
\begin{align}
 p(\theta)-[(1-\theta)v_0+\theta v_1]
       &=\sum_{j=-6}^5W_j(\theta)D_j,\label{comp:W-identity}\\
 W_j(\theta)&=\sum_{i\ge j+2}(i-j-1)L_i(\theta)
 -(1-\theta)\max(0,-j-1)-\theta\max(0,-j).\notag
\end{align}
Every \(W_j\) vanishes at both endpoints. Expand these polynomials
exactly in the degree-13 Bernstein basis on \([0,1]\). Since the basis
functions are nonnegative and sum to one, exact rational arithmetic gives
\begin{align}
 \sum_{j=-6}^5\max_m|[W_j]_{B,m}|
 &=\frac{768170636117}{2671391923200}<0.288,
 \label{comp:bernstein-W}\\
 \sum_{j=-6}^7\max_m|[L_j]_{B,m}|
 &=\frac{6675974205283}{2671391923200}<2.5.
 \label{comp:bernstein-L}
\end{align}
Thus \(p\) remains within \(0.288\max_j|D_j|\) of its endpoint
chord, and perturbing all samples by at most \(E_f\) changes the
interpolant by less than \(2.5E_f\).

For completeness, these fractions can be reconstructed without any
floating-point interpolation: form
\(L_j(\theta)=\prod_{i\ne j}(\theta-i)/(j-i)\) over
\(\mathbb Q\), form \(W_j\) by \eqref{comp:W-identity}, and for a
power polynomial \(\sum_{k=0}^{13}a_k\theta^k\) use the Bernstein
coefficients
\[
 b_m=\sum_{k=0}^m a_k\frac{\binom{m}{k}}{\binom{13}{k}},
 \qquad 0\le m\le13.
\]
Summing the largest absolute coefficients produces
\eqref{comp:bernstein-W}--\eqref{comp:bernstein-L} exactly.

Every frequency of \(G\) lies in \([-6,6]\). On a horizontal or
vertical line its fourteenth derivative is consequently bounded by
\(6^{14}L\), with \(L\) chosen over the whole interpolation stencil.
For sides, the coefficient bound is a positive sum of
\(\cosh(yjh)\), so its value at \(y=3/2\) bounds every stencil.
For a step \(\delta_x\), the real-variable interpolation remainder,
applied separately to the real and imaginary parts, is bounded by
\begin{equation}
 R=2L(6\delta_x)^{14}\frac{(7!)^2}{4\cdot14!}.
 \label{comp:interpolation-remainder}
\end{equation}
Indeed \(\theta(1-\theta)\le1/4\), and pairing the other factors gives
\(\prod_{j=-6}^7|\theta-j|\le(7!)^2/4\).
The factor 2 safely bounds the complex norm from the two component
remainders. The implementation uses \(\delta_x=1/40>\pi/128\)
horizontally, and \(\delta_x=1/32\) on the sides.

Interpolation is applied to the exact finite sum \(G\), followed by
the uniform quadrature estimate; no derivative estimate of \(g-G\) is
needed. Since the recorded sample error is \(E=E_f+q_0\),
\begin{equation}
 |g-p_{\rm computed}|\le2.5E_f+q_0+R<3E+R.
 \label{comp:true-interpolation}
\end{equation}
All stencils are complete: horizontal arrays extend at least nine nodes
past the right endpoint; the 49 vertical samples are at \(y=j/32\),
and tested segments \(8\le j\le39\) use only nodes 2 through 46.

\subsection{Continuous exclusion and polygon winding}
\label{comp:winding}
\label{comp:homotopy}

The chord from \(v_0\) to \(v_1\) has modulus at least
\(\min(|v_0|,|v_1|)-|v_1-v_0|\). Equations
\eqref{comp:bernstein-W} and \eqref{comp:true-interpolation} show that
the entire corresponding exact contour image avoids zero, and is
homotopic to that chord away from zero, if
\begin{equation}
 \min(|v_0|,|v_1|)-|v_1-v_0|
     -0.288\max_j|D_j|-3E-R>0.
 \label{comp:homotopy-test}
\end{equation}
The implementation pays for arithmetic in this comparison: endpoint
norms are multiplied by \(1-10^{-13}\); chord norms by
\(1+10^{-13}\); each second-difference norm is enlarged by
\(10^{-13}(|v_j|+2|v_{j+1}|+|v_{j+2}|)\); and the curvature term
by \(1+10^{-12}\). A further
\(10^{-12}(|v_0|+|v_1|+\max_j|D_j|)\) is subtracted. Here a norm
evaluation has relative error below \(3u\), a second difference and
its norm have absolute error below
\(8u(|v_j|+2|v_{j+1}|+|v_{j+2}|)\), and the remaining scalar
operations cost less than \(100u\) times the participating nonnegative
magnitudes. On an accepted segment the allowances \(3E+R\) do not
exceed the endpoint scale; hence the final subtraction covers these
operations as well.

For the polygon, a crossing of the positive real ray is decided by
the signs of the endpoint imaginary parts and of
\(\Re p\Im q-\Re q\Im p\). A half-open crossing convention counts
vertices on the ray once. The fast determinant test has allowance
\(10^{-14}(|\Re p\Im q|+|\Re q\Im p|)+10^{-290}\); if this does
not decide the sign, the determinant is evaluated as an exact rational
of the stored binary64 coordinates. A zero determinant in a
sign-changing segment is rejected. Thus the winding is an exact integer
for the computed polygon. The homotopy transfers it to the analytic
image of the entire contour.

\begin{table}[htbp]
\centering
\caption{Accepted finite-bridge contours. The clearance is the remaining
strict lower bound after all errors, interpolation, variation and rounding
allowances. The winding column uses the positive orientation of the
rectangle.}
\label{comp:bridge-table}
\begin{tabular}{@{}lrrr@{}}
\toprule
Edge & Segments & Clearance exceeds & Winding contribution\\
\midrule
Bottom, \(y=1/4\) & 3998371 & 323 & \(-72788\)\\
Top, \(y=5/4\), reversed & 3998371 & 2822 & \(+72788\)\\
Left, reversed & 32 & 246 & 0\\
Right & 32 & 42472 & 0\\
\bottomrule
\end{tabular}
\end{table}

The receipt records zero rejected segments among all 7996806 segments
and total winding zero. The exact function \(g\) is entire, so the
argument principle proves that \(\mathcal R\), including its boundary,
contains no zero. Multiplication by \(e^{\phi z}\) changes neither zeros
nor the winding on a closed contour, giving the same conclusion for
\(H_{t_0}\).

\section{Reproducibility and verification scope}
\label{comp:reproducibility}

The public mathematical supplement contains executable evaluators, arithmetic
checks, certificate outputs and a cryptographic manifest. A manifest
identifies the supplied bytes; it is not a mathematical certificate
by itself. The theorem relies on the analytic arguments above and in
the main text, together with successful strict inequalities from the
specified computations. A fresh run should regenerate the kernel and
contours, rather than accepting a receipt solely because its status is
\texttt{PASS}.

The exact-integer lane uses Python integers and rational arithmetic for
its enclosures and acceptance tests. The interval lane uses mpmath
interval arithmetic for scalar and contour evaluations; the modular
kernel uses MPFR with explicit directed rounding. The bridge transform
uses IEEE 754 binary64 arithmetic with rounding to nearest and the
forward bounds proved in Section~\ref{comp:rounding}. The build excludes
\texttt{fast-math}. The reference run used Linux x86-64, Python 3.12.16,
NumPy 2.3.5, mpmath 1.3.0, SymPy 1.14.0 and MPFR 4.2.2. The C++ kernel's fallback
MPFR declarations target the documented 64-bit Linux ABI; a port should
use the normal MPFR header or verify the corresponding ABI. These are
ordinary software and arithmetic assumptions of a computer-assisted proof,
not proof-assistant formalisation.

The source archive's replay guide distinguishes a complete reconstruction
from a faster check reusing the supplied node intervals. The complete
route regenerates the exact coefficient tables, low and moving contours,
scalar inequalities, all kernel intervals and the finite bridge. It then
checks the strict overlaps
\[
 1629\pi/128<40,
 \qquad 4000000\pi/128>120000\pi/\sqrt{15},
\]
the outer-strip heights, and the exact clock
\(219/800+1/32=61/200<t_*\).
The certificate outputs are evidence of these checks, not replacements
for the continuous or infinite quantifiers proved in the paper.

\clearpage
\hyphenation{Zimmermann correct}

\end{document}